%% file: paper.tex
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,graphicx,enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The spin-generated conformal field theory of the critical four-state Potts model},pdfauthor={Yan Ru Pei},pdfkeywords={four-state Potts model, orbifold, spin correlations, conformal field theory, vertex operator algebra}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\bfseries The spin-generated conformal field theory\\of the critical four-state Potts model}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026\\[3pt]\small\DOI{10.5281/zenodo.25278029}}
\begin{document}
\maketitle
\begin{abstract}
The three balanced signs of the four-state Potts model have identical individual laws. Those laws alone leave the mixed correlations undetermined. Under the stated square-lattice scaling, loop matching and chiral inputs, we identify all separated plane spin moments at criticality with those of the inversion orbifold of the rank-one lattice of squared generator length eight. The three signs have a common scalar and a common stress tensor at central charge one. The scalar null equation fixes the mixed normalization through a four-point problem on an elliptic cover. A comparison of untwisted products and an action permuting the three spins give the same reconstruction in the orbifold. Projections of spin words span every grade of all eleven extended sectors. Exterior spin tests then determine their sphere products in finite-energy matrix elements. The field extractions follow the mesh limit.
\end{abstract}
\input{intro}
\input{four}
\input{mixed}
\input{orb}
\section*{AI assistance}
AI tools assisted with developing and checking the mathematical arguments
and with drafting and editing this manuscript. The additional checks by
AI agents were informal.

\end{document}

%% file: intro.tex
\section{The three spin projections}

Label the colours by \(\mathbb Z_2^2\) and write \(X,Y,Z\) for the
three nonconstant characters. Each separates the colours into two pairs.
Even if all moments of each individual projection are known, one still
has to determine quantities such as
\(\langle X(0)X(t)Y(1)Y(\infty)\rangle\).
The same issue arises in the local theory. A stress tensor obtained from
\(X\) has the right two-point function to be the one obtained from \(Y\).
One needs a comparison in the same space to identify the two vectors.

We work with the critical ferromagnetic Potts model on the full square
lattice, with random-cluster edge parameter \(2/3\). Each insertion is
normalized by the square root of its unit-distance two-point function.
A separated moment always denotes the limit at distinct points before
any cluster is collapsed. The disk space is the completion of the span
of spin words for the reflected pairing, with null vectors removed.
The generated local fields are obtained by taking coefficients in disk
expansions of these continuum words. Products are tested on finite-energy
states.

Let \(L=\sqrt{8}\,\mathbb Z\) and let \(V_L^+\) be the subalgebra of
the rank-one lattice vertex operator algebra fixed by inversion. Write
\(M'\) for a graded contragredient. Our reference theory is the
charge-conjugation full field algebra of \cite[Theorem~3.8]{HK}.
We use the square-lattice hypotheses in Hypothesis~\ref{four:inputs}
and the chiral, free-boson and full-field inputs of
Sections~\ref{mixed:basis} and~\ref{orb:compare}. In particular we
require macroscopic loop matching with multiplicities and absolute
composition for disjoint groups in the reference theory.

\begin{theorem}\label{main:four}
Under these inputs, the three order spins have a common stress tensor
at central charge one. In a coherent normalization their separated
moments coincide with the sphere amplitudes of the three scalar tops of
weights \((1/16,1/16)\) in
\[
         \mathcal H=\bigoplus_{M\in{\rm Irr}(V_L^+)} M\otimes M'.
\]
Their mixed three-point constant is \(2^{1/4}\). Spin words span every
grade after projection and exterior words separate it. Consequently
the spin disk space is the graded completion of \(\mathcal H\) in the
induced metrics. All eleven extended sectors occur, and all algebraic
sphere products are determined in finite-energy matrix elements.
\end{theorem}

Here the eleven sectors refer to the extended chiral algebra. Their
weight characters, including descendants, are given in
Section~\ref{orb:cyclic}. We make no claim of exhaustion for arbitrary
microscopic observables, convergence of a torus partition function or
boundedness of unsmeared fields on the Hilbert completion.

The one-sign neutral charge sum is a theorem of
Chen and Xia \cite{CX}. For the distinct question of free boundary
scaling limits in a simply connected domain, see \cite{ADHLM}.
The full-plane ingredients here include the loop convergence in
\cite{HM} and the normalized point and matching estimates of
\cite{P2,Pn}. The continuum four-point predictions, including their
relation to connectivities, appear in \cite[Section~4.6]{PRS}.
We seek a common identification for all mixed spin words and the
local fields they generate.

A comparison of two long clusters first makes the scalar of dimension
\(1/2\) common to all three signs. Its own pair expansion gives a
common stress tensor. With the resulting Ward identities the scalar
null relation becomes an equation on an elliptic cover. Its cusp
conditions fix the mixed normalization. The odd-charge recursion and a
finite-dimensional calculation in each grade now suffice to recover the
remaining moments. We then compare the untwisted products on a tree of
fusion channels. Permuting three axes in a larger current algebra carries
this comparison to the twisted spins. The final step is a separation
argument. It explains why the moments distinguish every field even when
several sectors have equal lowest weights.

%% file: four.tex
\section{The reflected spin space and the common angular state}
\label{four:disk}

We use the full-plane critical square-lattice random-cluster model at \(q=4\).
Give each primal cluster an independent uniform colour in
\(\mathbb Z_2^2\), and let \(X,Y,Z\) be its three nontrivial real characters.
Put \(a_\delta^2=\phi^\delta[0\leftrightarrow e_\delta]\), where \(e_\delta\)
is a lattice approximant to \(1\), and normalize each lattice spin by
\(a_\delta^{-1}\). Set \(d=1/8\) and \(h=d/2=1/16\). In every fusion below
the mesh tends to zero with all insertion sites distinct before the
separations within the extracting pairs tend to zero.

\begin{hypothesis}[Square-lattice scaling inputs]
\label{four:inputs}
We use the following full-plane inputs on the critical square lattice.

\begin{enumerate}
\item Use H2 of \cite{Pn}, the convergence of the unoriented nested
medial loop ensemble to full-plane nested \(\mathrm{CLE}_4\), as supplied
in the Camia--Newman topology by Corollary~1.3 of \cite{HM}.
Use the subsequence coupling of \cite[Setup~5.1]{P2} and its
macroscopic matching \cite[Proposition~6.1]{P2}. In bounded windows
at a fixed positive macroscopic cutoff the matching holds
almost surely along a coupled subsequence of any mesh sequence.
It gives uniform convergence in parametrized distance up to
reparametrization. Use the matching with slack, choosing a larger
rational window and a smaller rational cutoff first as in
\cite[Proposition~6.1(a)--(c)]{P2}. Local finiteness and uniqueness apply to the
loops used in the disc tests and exclude two different macroscopic discrete loops
with the same limiting loop. The limiting loops are disjoint
Jordan curves. We use inversion invariance of this full-plane law
from \cite[Theorem~1]{KW}.
\item Use the normalized comparison and limit in
\cite[Theorem~1.2, Remark~1.5, Lemmas~3.2--3.3 and~5.1,
Propositions~5.2 and~6.1]{Pn}, with the
two-point comparison and transfer of
\cite[Propositions~3.6 and~6.3 and Lemma~6.2]{P2}. For any distinct \(x_i\) and
any approximating lattice sites, the probability of each specified
no-singleton partition, exact or with its blocks allowed to merge,
divided by \(a_\delta^n\), has a limit. For a partition \(Q\) with
blocks allowed to merge, the equal-radius continuum comparison is
the limit of \(Y_Q((r,\ldots,r);x)/y(r)^{n/2}\), where \(Y_Q\)
is the nested loop disc test. Choose one of the two proper
classes of the region adjacency tree by a single fair choice
for the entire ensemble. Require for each block one region of
that class which meets all discs in the block. The probability
of these simultaneous requirements is \(Y_Q\). Here \(y(r)\)
is the test with one block of size two and discs at \(0,1\). Conditional on the bonds, the colour rule gives a
nonzero term precisely when the mark characters multiply to the
trivial character on every block. The normalized two-point
connection limit is \(|x-y|^{-1/4}\).
\item For any one character \(A\) and any separated tuple the
single-sign law of \cite[Theorem~2.2, equations (2.2)--(2.3)]{CX},
in the normalization of \cite[Theorem~1.1, Remark~1.5 and Section~7]{Pn}, is
\begin{equation}\label{four:neutral}
 \left\langle\prod_{j=1}^n A(x_j)\right\rangle
 =2^{-n/2}\!
 \sum_{\substack{\xi_j\in\{-1,1\}\\\sum_j\xi_j=0}}
       \prod_{j<k}|x_j-x_k|^{\xi_j\xi_k/4}.
\end{equation}
The even moments in \cite{CX} use nearest lattice sites.
The normalization and extension to arbitrary approximants follow
from \cite[Theorem~1.1, Remark~1.5 and Section~7]{Pn}. Odd moments
vanish by colour symmetry. The two charge assignments at distance one give the factor
of two in the unit-distance two-point normalization.
\item Use critical box crossing with buffers, one-arm
quasi-multiplicativity and mixing
\cite[Theorem~2.1 and Propositions~2.3, 2.9]{DM}.
We use in particular the product upper bound for an event supported
in a box conditional on the edges outside a sufficiently large
fixed dilate. Its constant is uniform in the scale, and the bound
applies to nonmonotone events as well.
\end{enumerate}
\end{hypothesis}

Write \(S(V)\) for a separated mixed spin correlation,
extended linearly to finite sums of words, and write \(\Omega\)
for the empty word. The cluster rule gives invariance under
permutation of \(X,Y,Z\), and \(S(V)=0\) if the total character of
the word is nontrivial. Convergence along all approximants gives
continuity and uniform convergence on compact separated
configurations. For continuity one diagonally approximates any
convergent sequence of tuples by lattice tuples with vanishing
mesh and errors. For uniform convergence a sequence violating
uniformity has a subsequence converging to a separated tuple.

\begin{lemma}[Covariance and disk reflection]
\label{four:radial}
The mixed word correlations are Möbius covariant with dimension
\(d\) at each spin. The form obtained by reflecting the first
word in a separating circle is positive. In the unit disk it
defines a Hilbert space \(\mathcal H\) carrying a contraction
\(T_g\) for every Möbius map \(g\) taking the disk into itself,
acting by global covariance on words. In particular the radial
dilations are \(D_r=r^L\) for a nonnegative self-adjoint \(L\).
\end{lemma}

\begin{proof}
For the transfer of covariance we need the unequal-radius
version of the continuum comparison. Set
\(d_0=\min(1,\min_{i\ne j}|x_i-x_j|)/5\). At mark \(i\) use
the three radii \(r_i,r_i^{2/3}d_0^{1/3},r_i^{1/3}d_0^{2/3}\)
in the replacement of \cite[Lemmas~3.2--3.3]{Pn}. Take \(\max_i r_i\le d_0/K_2^3\)
and mesh at most \(\min_i r_i/u_0\) in the notation of that lemma.
For small mesh the site distances and the reference displacement
are at least \(4d_0\). The inequality
\(4d_0/\sqrt2-\max_i r_i>2d_0\) keeps the other requirements
outside the local square of half-side \(2d_0\). All other discs are
contained within \(d_0\) of their respective marks. The
exterior-target and dual-crossing bounds at that step thus have
the same buffer as in the equal-radius comparison. The weight
and target remain exterior measurable, and the block conditions
remain increasing. The per-site factor is the corresponding
two-point replacement factor with radius \(r_i\), up to relative
error \(O((r_i/d_0)^c)\) with \(c>0\).
Normalize by the square root of the two-disc comparison in
\cite[Proposition~3.6]{P2} separately at each site, translating
its lattice unit-displacement pair to that site and using
the same \(d_0\) in both comparisons. This cancels the
per-site factor by translation invariance.
For fixed radii, the transfer of \cite[Lemma~5.1 and Proposition~5.2]{Pn} uses a positive rational
cutoff less than one quarter of the minimum of \(2\min_i r_i\) and the minimum gap
\(\min_{i\ne j}(|x_i-x_j|-r_i-r_j)\). Every child enclosing a
test disc has diameter at least twice its disc radius, and if \(K(C)\) meets
two separated discs, \(C\) has diameter at least the gap since
\(K(C)\) lies in the convex hull of \(C\). The tangency exclusions are the
finitely many single-disc tests at the specified radii.
Consequently the macroscopic bijection transfers the tests with
a common vanishing perturbation of the radii. The type test uses
one global colour swap in the loop adjacency tree. Square-lattice
duality translates the disc centres by the dual shift and leaves
their radii fixed. In Steps A--C of \cite[Proposition~5.2]{Pn}
perturb all radii by the same amount. One compact containing the
discs suffices for the outer escape estimate. Enlarge the rational
window to include the ancestor paths between the finitely many
candidates, so their relative parities transfer together. Bound
the dual shift between the common perturbations \(\pm\eta\)
and let \(\eta\) decrease to zero. The relative errors of the site replacements
sum to \(O(\sum_i(r_i/d_0)^c)\) after the mesh limit. In particular,
with bounded ratios among the radii, the normalized limit is
\begin{equation}\label{four:discs}
 P_C(Q;x)=\lim_{\max_i r_i\downarrow0}
      \frac{Y_Q((r_i);x)}{\prod_i y(r_i)^{1/2}}.
\end{equation}

For a loop \(C\) put
\(K(C)=\overline{\operatorname{Int} C}
\setminus\bigcup_{J\text{ child of }C}\operatorname{Int}J\).
A connected open disc meets this region precisely when no open complementary
component contains the entire disc, which gives the
intersection test in \eqref{four:discs}. For a map \(g\) with
finite pole \(o\), the loops enclosing \(o\) form a bi-infinite
chain \((C_j)_{j\in\mathbb Z}\) from outside in. Almost surely the
pole is on no loop and is in none of these regions. Off the chain
\(gK(C)=K(gC)\). On the chain \(gK(C_j)=K(gC_{j+1})\).
Indeed inversion reverses the two chain boundaries of the
region, and the other child holes are carried to child holes by
Jordan separation. The induced bijection preserves region
adjacency and hence the unordered pair of proper colour classes.
Similarities require no change of the region indices. The law of
the loop ensemble is invariant under these maps by the inversion
input and similarity invariance.

By scaling and the two-point limit,
\(y(\lambda r)/y(r)\to\lambda^{1/4}\) for \(\lambda>0\),
using the two-disc test at separation \(1/\lambda\).
At each mark the image of the radius-\(r\) disc is between the
discs centred at \(gx_i\) of radii \((|g'(x_i)|\pm\eta)r\) for
small \(r\). The region bijection and monotonicity of the
disc test, followed by \eqref{four:discs} and \(\eta\downarrow0\),
give \(P_C(Q;x)=\prod_i|g'(x_i)|^d P_C(Q;gx)\).
Inclusion--exclusion on coarsenings gives the same rule for the
exact partition. All such coarsenings still have no singleton.
The colour rule now proves mixed covariance. Euclidean
reflection invariance follows on the square lattice.

In the unit disk put \(\vartheta z=1/\bar z\). Let reflection
conjugate coefficients and multiply each spin at \(z\) by
\(|z|^{-2d}\). Define \(\langle U,V\rangle=S((\vartheta U)V)\).
A finite Möbius chart, with the local derivative factors,
defines this pairing at infinity. Equivalently, a Cayley map to
a half plane takes \(\vartheta\) to line reflection and permits
evaluation at finite sites. For finitely many words above a
line, first approximate their sites in one half of a symmetric
free lattice box with a through-vertex dividing row. Conditional
on that row's spins the two halves are independent reflected
copies by the nearest-neighbour Potts law. The Gram form is
therefore an average of squared moduli. Exhaust the plane and
take the mesh limit to obtain positivity. Quotient by the
null space and complete. Word vectors vary continuously by
the Gram formula, including at the centre in a finite chart.
The closed space of words of any one sign embeds isometrically.
For any other separating circle, use affine coordinates.
Inside words paired with reflected exterior words then
satisfy Cauchy--Schwarz with the corresponding chart factors.

We record the bound used in the radial construction. For
a word of length \(n\ge2\), with nearest-neighbour distances
\(\ell_i\), one has
\begin{equation}\label{four:armbound}
 |S(V)|\le C_n\prod_i\min(1,\ell_i)^{-d}.
\end{equation}
A nonzero lattice term requires an arm from each mark to a
small fixed fraction of \(\min(1,\ell_i)\). The arm boxes and
their fixed dilates can be chosen disjoint. Apply mixing
successively to factor the upper bound. If \(\pi(R)\) is the
one-arm probability in lattice units, \(\pi(R)^2\) is comparable
to the axial two-point probability at distance \(R\).
For one direction use disjoint arm boxes. For the other extend
the arms to a large fixed multiple of \(R\) by
quasi-multiplicativity and box crossing. A surrounding open
circuit enclosing both starting points intersects both extended
paths. Box crossing gives a uniform circuit probability and
FKG gives the product lower bound. Fixed-factor changes in
radius follow from the same estimates. Normalize and use the
two-point limit to prove \eqref{four:armbound}. A singleton
word has mean zero.

On words \(T_g\) is pushforward with the spin metric factors.
Covariance and the chain rule give \(T_g^*=T_{\vartheta
g^{-1}\vartheta}\) in the pairing. The latter map takes the
disk into itself since \(g^{-1}\) takes the exterior into the
exterior. This identity preserves null vectors, and disk
automorphisms act unitarily. For \(D_r=T_{z\mapsto rz}\),
\(D_r=D_{\sqrt r}^2\) and \(D_r\) is symmetric on words. The
norms \(\|D_r V\|\) stay bounded as \(r\downarrow0\) on word
sums. Indeed apply \eqref{four:armbound} to
\(\langle V,D_{r^2}V\rangle\) in a chart regular near zero
and the reflected sites. Factors for inner mutual distances
are cancelled by the dilation prefactors. Then
\(\|D_rV\|^2\le\|V\|\|D_{r^2}V\|\). Iterating and using
boundedness as \(r^{2^k}\downarrow0\) gives contraction.
A strict disk map is a disk automorphism, a concentric
dilation and a disk automorphism in succession, by sending
the hyperbolic centre of its image disk to zero. General
disk maps follow by precomposing with \(z\mapsto rz\) and
using word continuity as \(r\uparrow1\).
The operators are strongly continuous by contraction and
density. The operator \(D_{e^{-1}}\) has zero kernel by
uniqueness of positive square roots and continuity at \(r=1\).
The spectral theorem applied to \(-\log D_{e^{-1}}\) gives
the asserted \(L\), first at rational logarithmic times and
then by continuity. Rotations commute with \(L\).
\end{proof}

\begin{lemma}[Four interface traversals]
\label{four:traversals}
In lattice units let \(p(r,R)\) be the plane probability of
four disjoint rounded medial interface traversals of the annulus
with radii \(r,R\), centred at a lattice vertex. For every
\(0<b<1\) there are \(C_b,r_0<\infty\) such that
\begin{equation}\label{four:traversalestimate}
 p(r,R)\le C_b(r/R)^b\qquad(R\ge 2r,\ r\ge r_0).
\end{equation}
\end{lemma}

\begin{proof}
Use the small turns of \cite{P2} at medial vertices. The
traversals are subarcs in the closed annulus joining its rims,
and the event is determined within a fixed additive enlargement.
It decreases under enlargement of the outer radius.

First suppose \(R/r\to\infty\). The probability of a witness
anywhere in \([-R,R]^2\cap\mathbb Z^2\) tends to zero.
Scale lengths by \(R^{-1}\). A loop meeting this central
window and leaving a ball of radius \(M\) has probability
\(O(M^{-c})\), uniformly for \(M\) large, by the circuit bound.
Indeed one side of the interface is followed by a connected
primal or dual cluster up to bounded lattice distance.
For fixed \(M\) apply the subsequence macroscopic matching in
a larger window at a fixed small cutoff. The arc loops all
have macroscopic diameter, so they match finitely many
disjoint Jordan loops. Use a single matching parametrization for
all arcs on a given loop. If witnesses persist, pass to centres
tending to \(x_*\) and track their four inner endpoints.
All converge to \(x_*\), so the matching puts all four on
one discrete loop corresponding to one limiting loop.
The inner endpoint parameters in its parametrization then
converge to the unique preimage of \(x_*\). A small
open parameter interval about that preimage has image
inside \(B_{1/3}(x_*)\). Eventually all inner endpoints are
inside the interval and the four outer endpoints outside.
At most two disjoint subarcs can leave it, one through each
endpoint. This excludes four. The subsequence criterion and
\(M\to\infty\) prove the vanishing witness probability.

We use the record-scale second moment argument of
\cite[Sections~2--3]{Tail}. If
\(2^{bk}p(r,2^kr)\) were unbounded, take along an unbounded
sequence, for each given inner radius, a maximizing index \(k\) among indices up to the
chosen scale, with the index-zero probability defined as one.
Write \(R=2^kr\) and \(p=p(r,R)\). These record indices satisfy
\(k\to\infty\), \(p\ge(r/R)^b\) and
\(p(r,2^jr)\le p(R/(2^jr))^b\) for \(0\le j\le k\).
For centres at distance \(s\ge C_0r\), restrict to a dyadic
outer radius \(u\) comparable to a sufficiently small fixed
multiple of \(s\), with \(2r\le u\le R\). With \(C_0\) large,
the supporting boxes have disjoint fixed dilates. Mixing bounds
the joint witness probability by \(C p(r,u)^2\), hence by
\(C'p^2(R/s)^{2b}\). For closer centres, including the
diagonal, the bound one is at most \(p^2(R/r)^{2b}\).
The witness count in the central window has first moment
comparable to \(R^2p\) and second moment at most \(C R^4p^2\),
by summing \(s^{-2b}\) in dimension two. Cauchy--Schwarz
gives a uniformly positive probability of a witness,
contradicting its vanishing. Monotonicity extends the resulting
dyadic bound to all \(R/r\ge2\).
\end{proof}

Two distinct primal clusters meeting \(B_{r/2}(x)\) and both
reaching outside \(B_{2R}(x)\) force the event of
Lemma~\ref{four:traversals}. To see this, join a vertex of each
cluster in the small disc by a segment. The rounded medial
loops separate thickened primal and dual clusters, as can be
seen by following the primal open and dual open edges along
the turns. For each of the two cluster regions the other
vertex is either outside its outer boundary or inside a child
hole. The corresponding boundary meets the segment by
separation. The two chosen loops are distinct since each has
only one adjacent primal cluster. The bounded side contains
one of the two entire long primal clusters. Since it reaches
outside \(B_{2R}(x)\), the loop cannot stay in \(B_R(x)\).
Each loop supplies two traversals by following its two
directions from inside the inner rim to the outer rim.

Consider two short pairs of respective full separations \(t,s\),
with centres in disjoint compact sets. For \(A\ne B\) among
\(X,Y,Z\), the colour rule gives
\begin{equation}\label{four:pairdifference}
 0\le S(A_1A_2A_3A_4)-S(A_1A_2B_3B_4)
    \le C(ts)^{b-1/4}\qquad(1/2<b<1).
\end{equation}
The difference counts the two exact cross-pair partitions
\(13|24,14|23\). In either partition every mark has an arm to
a small fixed fraction of its pair separation, and the two
clusters near each centre extend a fixed distance away.
Thus each centre forces four traversals between a large
fixed multiple of its pair separation and a small fixed
macroscopic radius. The small arm boxes, with dilates, miss
all other supports. The two annular events have disjoint
buffered outer boxes. Apply mixing first to the four small
arm events and then to the two annular events. Their costs
after normalization and the mesh limit are bounded by
\(C(ts)^{-1/4}\) by the two-point comparison and
\(C(ts)^b\) by \eqref{four:traversalestimate}, respectively.
The bounds are uniform in the directions of the pairs.

For \(u=r e^{i\theta}\) define the disk word combinations
\begin{align}
 P_A(z,u)&=r^{1/4}A(z+u/2)A(z-u/2),\label{four:normalizedpair}\\
 E_A(z,u)&=\sqrt2\,r^{-1/2}(P_A(z,u)-\Omega).
 \label{four:scalarapproximant}
\end{align}

\begin{lemma}[The common scalar and its double insertion]
\label{four:commonscalar}
At each \(z\) in the disk the \(E_A(z,u)\) converge in norm to
one vector \(\varepsilon(z)\), with error \(O_{\mathcal H}(r^{3/2})\).
At fixed distinct interior sites \(z,w\), the norm limit of
\(E_A(z,r)E_A(w,r)\), expanded as ordinary words at each
\(r>0\), is independent of \(A\).
Within one sign the separated scalar and spin correlations are
\begin{equation}\label{four:multicharges}
 2^{-n/2}\!
 \sum_{\substack{\xi_j=\pm1\\\sum_j m_j\xi_j=0}}
     \prod_{j<k}|x_j-x_k|^{m_jm_k\xi_j\xi_k/4},
 \qquad m_j\in\{1,2\},
\end{equation}
where \(m=1\) denotes the spin and \(m=2\) the scalar, with
dimensions \(m^2/8\).
\end{lemma}

\begin{proof}
For separated pairs write \(z_\pm=z\pm u/2\),
\(w_\pm=w\pm v/2\), and put
\[
 H=\tfrac14\log\left|
       \frac{(z_+-w_+)(z_--w_-)}{(z_+-w_-)(z_--w_+)}\right|,
 \qquad J=\prod_{\alpha,\beta=\pm}|z_\alpha-w_\beta|^{-1/4}.
\]
Formula \eqref{four:neutral} gives
\[
 S(E_A(z,u)E_A(w,v))
     =J+2|uv|^{-1/2}(\cosh H-1).
\]
Here \(H=O(|uv|)\) and \(J\) is analytic in the real coordinates
and even in each displacement. For a disk Gram kernel reflect
the first pair. The exact chord identity
\[
 |g(a)-g(b)|^2=|g'(a)g'(b)|\,|a-b|^2
\]
also holds with the absolute local metric factor for reflection.
It takes \(P_A\) exactly to the normalized reflected pair.
The reflected centre is \(\vartheta z+O(|u|^2)\), and the
reflected displacement \(u'\) has length
\(|u'|=|u|(|z|^{-2}+O(|u|^2))\) when \(z\ne0\).
Reflection of \(E_A\) thus contributes
\((|u'|/|u|)^{1/2}\), an even real analytic factor.
At \(z=0\) the same calculation uses a fixed finite
Möbius chart after reflection. For the same interior
centre on both sides the Gram kernel is an analytic part even
in each displacement plus \(O(|uv|^{3/2})\). The latter
extends continuously with zero value on either face.
This gives norm convergence by the Cauchy criterion.
In the squared error the four-term difference of the analytic
part is \(O(|u|^4)\) by evenness in both variables, and that of
the remainder is \(O(|u|^3)\). The norm error is therefore
\(O(|u|^{3/2})\). These arguments are locally uniform.
Applying \eqref{four:pairdifference} between a pair and its
reflection gives
\(\|E_A(z,u)-E_B(z,u)\|^2\le C r^{2b-1}\to0\), first off
the centre. Continuity in the finite chart gives the same
identity at the centre. We have proved equality of the limits
and the stronger norm bound
\(\|E_A(z,u)-E_B(z,u)\|\le C r^{3/2}\).

To prove \eqref{four:multicharges}, apply
\eqref{four:neutral} to any finite list of disjoint scalar
approximants and ordinary spins with the same sign. In a
normalized pair the equal assignments each contribute
\(r^{1/2}/2\) and net charge \(\pm2\) in the units of
\eqref{four:neutral}. The prefactor of \eqref{four:scalarapproximant}
leaves \(1/\sqrt2\) for each choice. Opposite assignments
have charge zero and weight \(1/2\) each. Averaging their
orientations gives an analytic function even in the
displacement. Subtracting its value at zero deletes that pair,
as prescribed by \eqref{four:scalarapproximant}. These
subtractions commute for any subset of neutral pairs. The
convergent Taylor series after the subtractions is
\(O(\prod_{j\text{ neutral}}r_j^2)\), which vanishes after
the corresponding scalar prefactors. The proof is uniform
for centres in separated compacts and arbitrary relative
radii. In Gram kernels the chord identity proves the same
statement with the reflected metric factors for dimension
\(1/2\). Cross kernels at independent sets of small radii
therefore have a common limit, proving norm convergence for
the double insertion, with continuity in its separated sites.

To compare the double insertions for \(A,B\), test against any
fixed mixed exterior word and change the pairs one at a time at
the common scale \(r\). Enclose just the changing pair in a
small disk whose centre is off that pair's centre. Its norm
difference is \(O(r^{3/2})\). The reflected exterior test has
norm \(O(r^{-1/2})\). To see this, expand the remaining
scalar approximant in the squared norm and apply \eqref{four:armbound}, whose
short-pair costs are cancelled by the normalizations of the
two copies of \(P\). All other separations and chart factors
stay bounded away from degeneracy. Each tested difference
is \(O(r)\) by Cauchy--Schwarz. Passing to the norm limits
and using density gives equality.
\end{proof}

Write \(C_1^A=A\), \(C_2^A=\varepsilon\), with the two-site
word of \(C_2^A\) defined by Lemma~\ref{four:commonscalar}. Put
\[
 B_m^A(u)=|u|^{m^2/4}C_m^A(u/2)C_m^A(-u/2),
 \qquad
 V_m^A(r)=\frac1{r^2}\int_0^{2\pi}
       e^{-2i\theta} B_m^A(r e^{i\theta})\,\frac{d\theta}{2\pi}.
\]
The integrals are norm integrals by continuity of the Gram
kernels. For \(w=u\bar v/4\), \eqref{four:multicharges} gives
\begin{align}
 \langle B_n^A(v),B_m^A(u)\rangle
    &=\cosh\!\left(\frac{mn}{2}\log
          \left|\frac{1-w}{1+w}\right|\right) \notag\\
    &\quad+\frac{\mathbf 1_{m=n}}2
         |uv|^{m^2/2}|1-w^2|^{-m^2/2}.
 \label{four:angulargram}
\end{align}
The reflected sites are \(\pm 2/\bar v\), and the normalized
pair absorbs their metric factors. Opposite signs in each
pair give the hyperbolic cosine. Equal signs in a pair require
equal charge magnitudes in both pairs and opposite total charges,
giving the second term. The first term expands as
\(1+(m^2n^2/8)(w^2+2|w|^2+\bar w^2)+O(|w|^4)\).
The second term contributes \(O(|uv|^{m^2/2+2})\) to the
selected harmonic. With the first slot conjugate linear the
two angular integrals select \(w^2=u^2\bar v^2/16\). Hence
\begin{equation}\label{four:angularlimit}
 \lim_{r,s\downarrow0}
    \langle V_n^A(s),V_m^A(r)\rangle=\frac{m^2 n^2}{128}.
\end{equation}
The limits exist in norm by the Cauchy criterion. The limit
for \(m=2\) is four times the limit \(U_A\) for \(m=1\), by
squaring the norm of their difference with that coefficient.
The entire \(m=2\) vector is common to all signs.
Thus \(U_X=U_Y=U_Z\), with squared norm \(1/128\).
Complex conjugation of coefficients in real-character words is
an isometry and gives the common conjugate mode.

\section{Stress insertions and mixed Ward recursion}
\label{four:ward}

At a centre \(z\) define the holomorphic stress approximation
and its conjugate by
\begin{equation}\label{four:stress}
 T_r^A(z)=8r^{-2}\int_0^{2\pi}e^{-2i\theta}
                P_A(z,r e^{i\theta})\,\frac{d\theta}{2\pi},
 \qquad
 \bar T_r^A(z)=8r^{-2}\int_0^{2\pi}e^{2i\theta}
                P_A(z,r e^{i\theta})\,\frac{d\theta}{2\pi}.
\end{equation}
In the lattice precursors, uniform convergence on separated
compact sets permits these angle integrations through the
mesh limit at fixed radii.

\begin{proposition}[Ward recursion]
\label{four:wardtheorem}
Any finite number of the approximations in \eqref{four:stress}
at distinct centres have joint limits in correlations with
separated mixed spin words, at arbitrary relative radii.
The limits are independent of the extracting signs.
Write \(W(\mathcal Z,\mathcal B;V)\) for these correlations,
where \(\mathcal Z,\mathcal B\) list the two stress chiralities
and \(V=\prod_j A_j(x_j)\) is an ordinary mixed word. They
are holomorphic in centres of \(\mathcal Z\) and antiholomorphic
in centres of \(\mathcal B\). For every new holomorphic stress
centre \(w\),
\begin{align}
 W(w,\mathcal Z,\mathcal B;V)
 &=\sum_j\left(\frac{h}{(w-x_j)^2}
             +\frac{\partial_{x_j}}{w-x_j}\right)
              W(\mathcal Z,\mathcal B;V) \notag\\
 &\quad+\sum_{z\in\mathcal Z}
        \left(\frac{2}{(w-z)^2}
             +\frac{\partial_z}{w-z}\right)
              W(\mathcal Z,\mathcal B;V) \notag\\
 &\quad+\frac12\sum_{z\in\mathcal Z}
       \frac{W(\mathcal Z\setminus z,\mathcal B;V)}{(w-z)^4}.
 \label{four:wardrecursion}
\end{align}
Derivatives are Wirtinger derivatives acting on the correlation.
The conjugate recursion exchanges the two chiralities.
\end{proposition}

\begin{proof}
We first give the analytic control for the extractions.
In one sign, any disk word containing separated normalized
pairs, together with separated spins of that sign, extends as
a vector real analytically in \(s_j=\sqrt{r_j}\) through zero,
jointly with the real positions and angles. The Gram kernel
between two words at independent parameter values is given
by \eqref{four:neutral} with one reflected copy. Within each
pair normalization leaves \(1\) for opposite assignments and
\(s_j\) for equal assignments. All remaining factors are
real analytic locally near vanishing displacements. This
follows by expanding the logarithms of \(1+\Delta/D\) where
\(D\) is a nonzero separated difference and \(\Delta\) is
the displacement correction. The chord identity handles
reflection, using a finite chart when needed.

For clarity, if a Gram kernel is jointly real analytic at the
two copies of a parameter tuple, the iterated difference
quotients for its vector coefficients converge in norm.
Their cross inner products converge to the corresponding
double Taylor coefficients, which gives the norm Cauchy
criterion. One-sided differences suffice at \(s_j=0\).
The diagonal coefficient estimates bound the norms of the
vector Taylor coefficients geometrically. The locally
convergent vector series equals the original vectors by
expanding the squared norm of their difference with the
Gram kernel. In particular the argument also gives norm
continuity and local uniformity of all derivatives. The
constant in a normalized pair is pair deletion by the two
opposite assignments. For each sign branch the coefficient
of degree \(j\) in the displacements has angular frequencies
of magnitude at most \(j\), with an extra factor \(s_j\)
in the equal-sign branch. Thus the degree below four in
\(s_j\) has zero second angular harmonic. These statements hold
as vector identities, by testing against the dense one-sign
word span.

Here is the direct one-sign Ward computation, including the
normalization. Write \(q_j=\xi_j/\sqrt8\),
\[
 G_\xi=\prod_{j<k}|x_j-x_k|^{2q_jq_k},\qquad
 P_\xi(w)=\sum_j\frac{q_j}{w-x_j},\qquad K(w,z)=(w-z)^{-2}.
\]
At a neutral pair \(a\) the charges are \(\pm\eta_a/\sqrt8\)
with \(\eta_a=\pm1\). The sum of the cross logarithms with the ordinary
spectators has linear holomorphic coefficient
\(\eta_a P_\xi(z_a)/\sqrt8\).
The cross logarithm between two such pairs is odd separately
in their holomorphic displacements. Its bilinear coefficient
is \(\eta_a\eta_b K(z_a,z_b)/8\). Indeed the logarithm is
the signed sum of
\(\log(1+(\lambda u_a-\mu u_b)/(2(z_a-z_b)))\)
with weights \(\eta_a\eta_b\lambda\mu/8\).
Terms of higher degree in a selected variable do not contribute
to its degree-two extraction. An antiholomorphic mode sets its
holomorphic displacement to zero, so opposite chiralities
share no cross term. Equal assignments have the extra factor
\(s_a\) and vanish after harmonic extraction and division by
\(r_a^2\). The phase selects degree two in the desired complex
displacement and degree zero in its conjugate in the surviving
terms. The factor \(8\) cancels \((\eta_a/\sqrt8)^2\), and
the sum of pair sign choices cancels the added normalization
\(1/2\) per neutral pair. The result for given \(\xi\), before
summing with \(2^{-n/2}\), is the coefficient of every \(u_a^2\)
and \(v_b^2\) in
\begin{equation}\label{four:stressgenerating}
 G_\xi
 \exp\!\left(\sum_{a}u_a P_\xi(z_a)
        +\sum_{a<a'}u_a u_{a'}K(z_a,z_{a'})\right)
 \overline{\exp\!\left(\sum_b v_b P_\xi(b)
        +\sum_{b<b'}v_b v_{b'} K(b,b')\right)} .
\end{equation}
The bar conjugates the coefficient functions and leaves the
formal variables \(v_b\) fixed. Absolute convergence near
zero displacements justifies the joint extractions.

If \(H_\xi\) is \eqref{four:stressgenerating}, the coefficient
for one new \(w\) inserts
\(\tfrac12(P_\xi(w)+\sum_a u_a K(w,z_a))^2 H_\xi\).
This is rational in \(w\), decaying at infinity by
neutrality. At a spin \(x_j\) its double pole is
\(q_j^2H_\xi/2=hH_\xi\) and the simple pole is
\(\partial_{x_j}H_\xi\), by differentiating the logarithms
and \(P_\xi\).
At a stress \(z_a\), remove its \(u_a K(w,z_a)\) term and
call the remaining sum \(R_a(w)\). The fourth, second and
first pole coefficients are respectively
\(\tfrac12 u_a^2 H_\xi\), \(u_a R_a(z_a)H_\xi=
u_a\partial_{u_a}H_\xi\), and \(u_a R_a'(z_a)H_\xi=
\partial_{z_a}H_\xi\). Extracting all variables gives
\eqref{four:wardrecursion} for a single sign. In particular
the single-stress law holds for that sign with any number
of ordinary spectators.

For a fixed separated mixed exterior word, isolate one
extracting pair in a disk. The vector analytic argument gives
its norm limit. It is common to all signs by
\eqref{four:angularlimit} in a disk centred at the pair,
with the factor fixed under affine rescaling. On a fixed
disk with variable interior centre the mode is real analytic,
and single-sign exterior tests make it holomorphic by the
one-sign Ward law. The tests are dense in its closed one-sign
space, so the Cauchy--Riemann identity holds for the vector
and hence for mixed tests. To determine the pole as the
stress centre \(w\) approaches a spectator \(A_j(x_j)\), use
a disk with just these two centres and extract with the same
sign \(A_j\). The vector with the extra spectator exists
and is holomorphic in the punctured disk by the same reasoning.
Compute its negative Laurent coefficients by norm contour
integration. The one-sign Ward formula identifies them by
density as \(hA_j(x_j)\) and \(\partial_{x_j}A_j(x_j)\),
with all higher pole coefficients zero. Testing the vector
against arbitrary mixed exterior words gives the same
principal parts. At infinity an isolating disk of radius
\(|w|/3\) gives stress-vector norm \(O(|w|^{-2})\) by affine
scaling. The reflected exterior norm is bounded by
\eqref{four:armbound}, since spins and their reflections
have separated internal sites and the two groups are separated
by order \(|w|\). The chart factors in physical coordinates
are bounded. Liouville's theorem now gives the single
holomorphic stress formula for arbitrary mixed \(V\),
\begin{equation}\label{four:mixedoneward}
 \langle T(w)V\rangle=
 \sum_j\left(\frac{h}{(w-x_j)^2}
            +\frac{\partial_{x_j}}{w-x_j}\right)S(V).
\end{equation}

We next justify joint limits for mixed pairs. Keep the
centres and single sites in disjoint small neighborhoods.
Choose one fixed isolating disk for each varying group.
The exterior norm for that group is uniformly bounded
while all other radii shrink. Its squared norm is a
correlation of the exterior groups and their reflected
copies, so \eqref{four:armbound} cancels each short-pair
cost against its \(r_j^{1/4}\) factor. All external centre
differences and the reflected chart factors stay regular.
For each group the single-sign vector analytic argument
then gives bounded holomorphic extensions separately in each
real parameter, with bounds uniform for all other parameters
in a sufficiently small real box.

A joint extension follows even through the faces \(s_j=0\).
Uniform first derivative bounds give continuity up to the
closed box, and normal families preserve the separate
extensions on its faces. Rescale each real interval to
\([-1,1]\) and substitute \(\cos\theta\) for the rescaled
variable. The periodic function extends separately to a
uniform strip with the other variables real. Shifting the
contour in a coordinate of largest Fourier frequency \(k_j\)
bounds its multivariate Fourier coefficient by
\(C\exp(-b\max_j|k_j|)\) with \(b>0\).
By evenness this is a Chebyshev series. On a product of
complex ellipses given by \(x=(w+w^{-1})/2\) with
\(e^{-\eta}\le |w|\le e^\eta\), the polynomial of index
\(|k_j|\) is bounded by \(e^{\eta |k_j|}\). Take \(\eta\)
times the number of variables less than \(b\). The series
converges normally there and agrees with the original
function on the real box. This proves joint real analyticity
near the corner and in separated positions. Compact angle
ranges are covered by finitely many such boxes.

Projecting a pair angle to a second harmonic annihilates
degrees below four in \(s_j\) by the isolated vector identity.
Analyticity extends these vanishings to the other faces.
Each projected correlation is thus divisible by the product
of \(s_j^4\) over its stress pairs, after all projections.
The joint limits agree with any order of successive
extractions, locally uniformly with position derivatives.
By first extracting one pair against ordinary spins at the
other positive radii, the resulting coefficient is independent
of its sign. The same argument taking a specified centre first
preserves holomorphy or antiholomorphy there.

Finally apply \eqref{four:mixedoneward} at a new \(w\) with
all other pairs uncollapsed. For a pair centred at \(z\)
with displacement \(u\), put \(L_\pm=(w-z\mp u/2)^{-1}\)
and \(L=(w-z)^{-1}\). After including its normalization the
sum of its two Ward operators is
\begin{equation}\label{four:pairward}
 \frac{L_++L_-}{2}\partial_z
  +(L_+-L_-)\partial_u
  +h\left(L_+^2+L_-^2-\frac{2(L_+-L_-)}u\right).
\end{equation}
The coefficients of \(\partial_z,u\partial_u,1\) have
expansions \(L+u^2 L^3/4+O(u^4)\),
\(L^2+u^2 L^4/4+O(u^4)\), and \(h u^2 L^4+O(u^4)\),
respectively. Here \(u\partial_u=(s\partial_s/2-
i\partial_\theta)/2\) takes eigenvalue two on
\(s^4e^{2i\theta}\) and zero on \(s^4e^{-2i\theta}\).
The constant in the pair series deletes the pair, so its
centre derivative is zero. The holomorphic extraction in
\eqref{four:pairward} therefore gives
\(L\partial_z+2L^2\) on the surviving stress, and the
additional term \(8h L^4=\tfrac12 L^4\) on the correlation
with this pair deleted. The barred extraction gives only
\(L\partial_z\) on that centre, which vanishes by
antiholomorphy. These extractions prove
\eqref{four:wardrecursion}. The fourth pole is \(c/2\) with
\(c=1\), and the conjugate proof gives the other chirality.
\end{proof}

\section{The common scalar and its null equation}
\label{four:bpz}

The joint analyticity in the proof of
Proposition~\ref{four:wardtheorem} also gives all separated
mixed spin, stress and scalar correlations. A scalar insertion
is \(\sqrt2\) times the coefficient of \(s=\sqrt r\) in
\(P_A\), with the constant deleted. Successive coefficient
extraction agrees with all simultaneous limits of these
vacuum-subtracted quotients, since the multivariate differences
are divisible by each desired scalar variable. The coefficient
is independent of the extracting sign by
Lemma~\ref{four:commonscalar} and isolated disk tests with the
other pairs at positive radii. The same applies in the
presence of angular extractions. The chord identity transports a
normalized pair exactly. Under a Möbius change of chart its
midpoint moves to \(gz+O(r^2)\) and its separation changes
by \(|g'(z)|(1+O(r^2))\). These changes give the scalar metric
factor \(|g'(z)|^{1/2}\), and the scalar is a primary. In
particular \eqref{four:multicharges} gives
\(\langle\varepsilon(x)\varepsilon(y)\rangle=|x-y|^{-1}\).
Its two Ward weights are \(1/4\). Indeed in
\eqref{four:pairward} the coefficients up to the scalar
order are \(L\partial_z+L^2 u\partial_u\), and
\(u\partial_u\) acts on the angle-independent \(s\)
coefficient by \(1/4\). Thus \eqref{four:wardrecursion} holds
with the same additional primary terms for scalar spectators.

\begin{theorem}[Scalar null equation]
\label{four:scalarnull}
Let \(Y_0=\prod_j D_j(y_j)\), where \(D_j\) is any of
\(X,Y,Z,\varepsilon\) and all the sites and \(x\) are distinct.
Then \(G(x;Y_0)=\langle\varepsilon(x)Y_0\rangle\) satisfies
\begin{equation}\label{four:nulleq}
 \partial_x^2 G(x;Y_0)=
    \sum_j\left(\frac{h_j}{(x-y_j)^2}
                 +\frac{\partial_{y_j}}{x-y_j}\right)G(x;Y_0),
 \qquad
 h_j=
 \begin{cases}
  1/16 & (D_j\in\{X,Y,Z\}),\\
  1/4 & (D_j=\varepsilon).
 \end{cases}
\end{equation}
The conjugate equation holds.
\end{theorem}

\begin{proof}
First take all ordinary spectators of one sign \(A\).
In a summand of \eqref{four:multicharges} let \(a=\pm
2/\sqrt8\) be the charge at \(x\) and \(q_j=\pm1/\sqrt8\)
the charges at the spectators. Put \(P=\sum_j q_j/(x-y_j)\).
The second \(x\) derivative divided by the summand is
\(a^2P^2-a\sum_j q_j/(x-y_j)^2\).
For the right hand side, the two derivatives from each
spectator pair \(j,k\) give jointly
\(q_jq_k/((x-y_j)(x-y_k))\). The weight terms supply the
diagonal of \(P^2/2\), and the derivatives of the factors
involving \(x\) give \(-a\sum_j q_j/(x-y_j)^2\). This
proves the equality since \(a^2=1/2\).

To transfer it to arbitrary mixed ordinary words, choose a
disk enclosing \(x\) and a small positively oriented contour
around \(x\), with all spectators outside the disk. Use one
sign \(A\) for both extracting pairs of \(T(w)\varepsilon(x)\).
For distinct \(w,x\) the vector with both insertions exists in
the closed \(A\) space by the analytic Gram argument for
several pairs. On the compact contour the reflected Gram
kernel is real analytic across the zero pair scales, since
the reflected pairs are separated both within their copy
and from the first copy. Its double Taylor coefficients
justify the norm integrations and position derivatives.
Consider the vector
\begin{equation}\label{four:nullvector}
 \oint \frac{T(w)\varepsilon(x)}{w-x}\,\frac{dw}{2\pi i}
                     -\partial_x^2\varepsilon(x).
\end{equation}
Against one-sign exterior tests, the contour picks the
constant Laurent coefficient of the scalar Ward identity.
The poles at \(x\) contribute zero, and the remaining
terms give the right hand side of \eqref{four:nulleq}.
The one-sign computation makes \eqref{four:nullvector}
orthogonal to the dense ordinary test words of its own
space, so it is zero. Finite reflected sites suffice for
density by norm continuity in a finite chart. Testing
against mixed exterior words now gives the equation with
mixed ordinary spectators.

To add scalar spectators, substitute separated spin pairs
there and take their commuting scalar coefficients. The
position derivatives pass through extraction by joint
analyticity, and each pair's two Ward operators turn into
the primary operator of weight \(1/4\) by
\eqref{four:pairward}. This proves \eqref{four:nulleq}.
Complex conjugation gives the other equation.
\end{proof}

The normalization can also be read from the leading scalar
product with any spin. For fixed separated ordinary mixed
spectators \(V\) and \(A\in\{X,Y,Z\}\),
\begin{equation}\label{four:scalarspin}
 \lim_{x\to y}|x-y|^{1/2}
          \langle\varepsilon(x)A(y)V\rangle
      =2^{-1/2}\langle A(y)V\rangle .
\end{equation}
In an isolating disk use the sign \(A\) for both insertions.
The two opposite assignments in \eqref{four:multicharges}
have net charge \(\pm1/\sqrt8\) and internal factor
\(|x-y|^{-1/2}\). Their two-site prefactor divided by the
one-site spin prefactor is \(1/\sqrt2\). The same-sign
assignments have factor \(|x-y|^{1/2}\) and vanish after
normalization. The ordinary scalar-spin vector itself is
given by the joint Gram coefficient argument in the disk.
Applying this charge comparison in its Gram kernel, with
independent separations on its two reflected sides, gives
norm convergence to \(A(y)/\sqrt2\) by the squared
difference formula. The reflected chart factors are the
scalar and spin primary factors and combine to the factor
of the surviving spin after multiplication by the
rescaled separation. Cauchy--Schwarz now permits the
arbitrary exterior test in \eqref{four:scalarspin}.

%% file: mixed.tex
\section{The mixed four-point function}\label{mixed:elliptic}

Let \(X,Y,Z\) be the three nonconstant sign characters of the four colors, so \(XYZ=1\) on a single color. Take the full-plane critical square-lattice scaling limits with unit two-point normalization. The mesh limit at separated marks precedes every local limit below.

For distinct characters \(A,B\), put \(C=AB\) in the character group. Write \(d=1/8\), and normalize infinity by \(D(\infty)=\lim_{w\to\infty}|w|^{2d}D(w)\) in correlations for each spin \(D\). Then
\[
 \langle X(z_1)Y(z_2)Z(z_3)\rangle
      =2^{1/4}\prod_{i<j}|z_i-z_j|^{-1/8}.
\]
Write \(\tau=x+iy\) in the upper half-plane, \(q=e^{\pi i\tau}\), and take \(t=\theta_2(0,\tau)^4/\theta_3(0,\tau)^4\). The four-spin function is
\begin{equation}\label{mixed:four}
 S(t)=\langle A(0)A(t)B(1)B(\infty)\rangle
 =\frac{\displaystyle\sum_{a,k\in\mathbb Z}(-1)^a
       \exp\{2\pi iak x-\pi(2a^2+k^2/2)y\}}
       {|t(t-1)|^{1/4}|\theta_3(0,\tau)|^2}.
\end{equation}
Every \(t\in\mathbb C\setminus\{0,1\}\) occurs, and the result holds for every choice of lift. Möbius covariance, the pure projection law and the vanishing of correlations with nontrivial total character give every spin correlation through four sites. We also obtain the leading fusion coefficient for \(A B\) with arbitrary separated mixed spin spectators.

\subsection{Inputs and the crossed channel}

The following analytic properties of the spin and scalar insertions suffice for the elliptic argument.

\begin{itemize}
\item The spins are Möbius primary fields of dimension \(d\). Label permutations preserve their correlations and fix the scalar. Separated correlations are real analytic.
\item The normalized same-sign pair has constant term given by deletion of that pair and is analytic in the square root of the separation and its angle, locally uniformly with the center and spectators varying. Thus \(|t|^{1/4}S(t)\) has limiting value one at zero and the indicated angular expansion there.
\item The common scalar \(\varepsilon\) of weights \((1/4,1/4)\) is the coefficient of \(\sqrt{r}\) times \(\sqrt2\) in a same-sign normalized pair of separation \(r\). It is a Möbius primary, by the normalized pair chord identity. Its separated mixed correlations are real analytic. For \(G=\langle\varepsilon(z)\prod_j D_j(w_j)\rangle\), with all \(D_j\) spins, use both chiralities of
\begin{equation}\label{mixed:bpz}
 G_{zz}=\sum_j\left(\frac{1/16}{(z-w_j)^2}
                      +\frac{\partial_{w_j}}{z-w_j}\right)G .
\end{equation}
We need the local expansion
\begin{equation}\label{mixed:spin-scalar}
\begin{aligned}
 |s|^{1/2}\langle\varepsilon(w+s)D(w)Y\rangle
   &=F(s,\bar s)+|s|H(s,\bar s),\\
 F(0,0)&=2^{-1/2}\langle D(w)Y\rangle.
\end{aligned}
\end{equation}
with \(F,H\) real analytic for fixed separated spectators. Indeed isolate the two sites in a disk and extract the scalar with character \(D\). In the single-sign Gram kernel the two charges are \(\pm 2/\sqrt8,\pm1/\sqrt8\), by same-sign extraction in the neutral sum. Opposite orientations give the internal factor 1 after normalization, equal orientations give \(|s|\). The remaining factors are real analytic in the two real components of \(s\) and independently in those on the reflected side, using a finite chart avoiding the reflection pole. The reflected internal factor uses the chord identity with a positive analytic metric. On putting \(s=\zeta^2\), this kernel extends analytically through \(\zeta=0\). The Gram criterion (Taylor difference quotients in the two slots give norm Taylor vectors by subtraction, and analytic diagonal bounds give convergence) proves the analytic extension in \(\zeta,\bar\zeta\) of the vector. Testing against pure words gives only monomials with both exponents even or both odd and fixes the constant by the opposite orientations. Density in the pure subspace transfers those identities to the vector. This proves \eqref{mixed:spin-scalar}, including smoothness after the branched substitution. The same argument applies at infinity in the reciprocal chart. The elliptic proof uses this expansion with local uniform bounds on two spatial derivatives in the square-root chart on compact separated sets. The lattice argument obtains these bounds from the Gram kernel on fixed isolating disks and the nearest-distance bound for the reflected exterior norms.

\end{itemize}

Let \(K=\langle A(0)B(1)C(\infty)\rangle\). The cluster-coloring representation gives \(K\ge0\) for the lattice normalization. On a comparison sphere it suffices to have the additive crossed-channel estimate \(S(1-\rho)=\rho^{-1/8}(K^2+o(1))\). This supplies the bound \(S=o(\rho^{-1/4})\) used at the cusp, including when \(K=0\). Both chirality equations apply separately to complex-valued correlations. The argument then gives \(K^2=\sqrt2\), and a common sign change selects the lattice root if needed. On the lattice, for \(\rho\downarrow0\) we will show
\begin{equation}\label{mixed:cross}
 S(1-\rho)=(1+O(\rho^\eta))\,K^2\rho^{-d}
\end{equation}
for some \(\eta>0\). Only an upper bound \(o(\rho^{-1/4})\) is needed to fix the four-point function. The sharper relation identifies \(K\).

For the lattice comparison we use the formula for spin moments as probabilities of neutrality on each global cluster, the FKG inequality, a polynomial bound for absence of a surrounding primal circuit between scales \(l,m\) of order \(O((l/m)^c)\) from critical RSW, and one-arm ratio mixing \cite[Proposition~3.5(iii)]{P2}. In the latter, for \(v-2\ge K_0m\), a nonempty \(D\subset\Lambda_m\), a nonnegative observable \(U\) of the induced edges in \(\Lambda_m\), and a measurable union \(T_*\) of exterior open clusters after deleting the edges of \(\Lambda_v\), disjoint from \(\Lambda_{v-2}\), one has
\[
 \phi[U\,{\bf1}_{D\leftrightarrow T_*}]
    =(1+O((m/v)^c))\,p_D(U)\,\phi[D\leftrightarrow T_*].
\]
The factor \(p_D\) is independent of the exterior target. Use the square lattice in the length units of that proposition. All scales below exceed its fixed lower cutoffs in the mesh limit.

Take inner marks within \(\rho\) of 1, of total character \(C\), and exterior marks at distance at least \(1/2\), also of total character \(C\). Allow a single \(C\) as either group. In lattice units with \(N\) units per continuum length, take concentric boxes about 1 at scales \(l,m,v,w\) asymptotic to \(2\rho N,\rho^{2/3}N,\rho^{1/3}N,N/4\). Put \(D=\Lambda_l\). Let \(U\) indicate that every open component in \(\Lambda_m\) missing its boundary is neutral among inner marks. After deletion of the edges of \(\Lambda_v\), take the unique exterior component of nontrivial mark product for \(T_*\), taking \(T_*=\varnothing\) when uniqueness fails. Any such component has a mark outside \(\Lambda_w\), so the two-unit margin follows from the edge length bound. The event \(J=\{D\leftrightarrow T_*\}\) uses all original edges for the connection. Both \(U\) and \(J\) are increasing. Once the component is unique, opening an exterior edge can only enlarge it or merge neutral components.

Let \(E\) denote global neutrality on each cluster. It too is increasing. On \(E\) we have \(U=1\). If there is a surrounding primal circuit strictly between \(v,w\), every exterior component of nontrivial product has to reach the boundary of \(\Lambda_v\) to be balanced globally. Each such component meets that circuit, hence there is just one, and its global cluster has an inner mark. This gives \(J\). Conversely on \(U=1,J\), a surrounding primal circuit strictly between \(l,m\) connects every inner marked component reaching the boundary of \(\Lambda_m\) to the path witnessing \(J\). Every remaining inner and exterior contribution is neutral, giving \(E\). Use circuits with fixed buffers to avoid boundary-edge conventions. By FKG the two exceptions cost a relative \(O(\rho^\eta)\) against \(E\) and \(\{U=1\}\cap J\), respectively. Ratio mixing now gives
\[
 \phi[E]=(1+O(\rho^\eta))p_D(U)\,\phi[J].
\]
The two factors depend separately on the inner and outer marks. Cross-multiply for the two choices of each group. All per-spin normalizations cancel, and one can pass to the mesh limit at fixed \(\rho\). The bounds are uniform in the exterior positions, so one can then pass to infinity in the spin chart.

Specifically compare the inner pair \(A(1-\rho),B(1)\) with \(C(1)\), and outer \(A(0),B(\infty)\) with \(C(\infty)\). The reference two-point function is 1, and the two three-point functions are \(K\rho^{-d}\) and \(K\) by covariance. This proves \eqref{mixed:cross}. More generally with fixed separated mixed spin word \(Y\) outside a neighborhood of \(w\), translation and scaling give
\begin{equation}\label{mixed:AB-fusion}
 \langle A(w+s)B(w)Y\rangle
   =(1+O(|s|^\eta))K|s|^{-d}\langle C(w)Y\rangle .
\end{equation}
A total-character mismatch makes both sides zero.

\subsection{Elliptic coordinates}

Use periods \(1,\tau\), and in this section abbreviate \(\theta_j(0,\tau)\) to \(\theta_j\). Our series conventions are
\[
 \theta_3(u,\tau)=\sum_{n\in\mathbb Z}q^{n^2} e^{2\pi i n u},\quad
 \theta_4(u,\tau)=\theta_3(u+1/2,\tau),
\]
\[
 \theta_2(u,\tau)=\sum_{n\in\mathbb Z}q^{(n+1/2)^2}e^{2\pi i(n+1/2)u},\quad
 \theta_1(u,\tau)=\theta_2(u-1/2,\tau).
\]
These solve \(\partial_u^2\theta_j=4\pi i\partial_\tau\theta_j\) by differentiation. Write \(\theta=\theta_1(u,\tau)\), with derivative \(\theta'\) in \(u\). Then \(\theta\) is odd and has multipliers \(-1,-e^{-\pi i\tau-2\pi i u}\) for the two periods. Integrating \(\theta'/\theta\) around a translated fundamental parallelogram gives \(2\pi i\), hence precisely one simple zero, at 0 modulo periods. Half-period translations of this series give the other three theta functions up to nonvanishing exponential factors, so their constants are nonzero.

The even elliptic map
\[
 z=z(u,\tau)=\frac{\theta_2^2\,\theta_4(u,\tau)^2}
                   {\theta_3^2\,\theta_1(u,\tau)^2}
\]
has a double pole at 0 and no other poles modulo periods. At the half-periods \(\tau/2,1/2,(1+\tau)/2\) it has values \(0,1,t\), respectively, by substitution in the series. These values are distinct since the map has degree two and each half-period is ramified by evenness. Put \(P=P(z)=z(z-1)(z-t)\), \(T=t(t-1)\). Then
\begin{equation}\label{mixed:cover}
 z_u^2=L^2P,\qquad
 L^2=\frac{4\theta_3^2\,\theta_1'(0,\tau)^2}{\theta_2^2\theta_4^2},
 \qquad z=\frac4{L^2u^2}+O(1) \quad (u\to0).
\end{equation}
Indeed the quotient \(z_u^2/P\) has no poles and its constant follows at zero.

For \(\tau\mapsto\tau+1\) with \(u\) unchanged the new map is \((z-t)/(1-t)\), since the two normalized even elliptic functions with at most a double pole at zero agree at the new zero and unit half-periods. Their difference after matching principal parts is constant, which proves this normalization principle. For \(\tau\mapsto-1/\tau,\ u\mapsto u/\tau\), the new map is \(1-z\). Thus \(t\mapsto t/(t-1),1-t\), respectively. The series give
\[
 \theta_1(u/\tau,-1/\tau)
   =-i(-i\tau)^{1/2} e^{\pi i u^2/\tau}\theta_1(u,\tau),
 \qquad
 (\theta_2,\theta_3,\theta_4)(0,-1/\tau)
   =(-i\tau)^{1/2}(\theta_4,\theta_3,\theta_2)(0,\tau).
\]
For example, periodize \(f(s)=e^{\pi i\tau s^2+2\pi i u s}\), with Fourier transform
\(\widehat f(k)=(-i\tau)^{-1/2}e^{-\pi i(u-k)^2/\tau}\).
In \(\sum_{n} f(n+\alpha)e^{2\pi i(n+\alpha)\beta}\) the Fourier series is
\(\sum_k e^{2\pi i k\alpha}\widehat f(k-\beta)\), giving the identities with \(\alpha,\beta=0,\pm1/2\). The square root is positive for positive imaginary \(\tau\). In particular \(1-t=\theta_4^4/\theta_3^4\). Write
\[
 J(u,\tau)=e^{-2\pi(\Im u)^2/y}|\theta_1(u,\tau)|^2 .
\]
It is periodic in \(u\), invariant under \(\tau\mapsto\tau+1\) by the series, and for
\(\gamma=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)\in {\rm SL}_2(\mathbb Z)\) one has
\begin{equation}\label{mixed:J}
 J\left(\frac{u}{c\tau+e},\gamma\tau\right)
      =|c\tau+e|J(u,\tau).
\end{equation}
This follows for inversion from the preceding formula and then by composition, since translation and inversion generate the group by the Euclidean algorithm.

The map \(t(\tau)=16q+O(q^2)\) is nonconstant, and its image is open and relatively closed in \(\mathbb C\setminus\{0,1\}\). For closedness move a sequence of \(\tau\)'s to \(|\Re\tau|\le1/2,\ |\tau|\ge1\) by integral modular transformations. This is possible by maximizing the imaginary part (the discrete lattice admits a shortest nonzero denominator \(c\tau+e\)), translating, then observing that inversion cannot increase it. Pass to a subsequence with the same permutation of the three finite half-periods. The new \(t\)'s are given by a fixed Möbius permutation of \(0,1,\infty\) applied to the old ones. Escape to \(i\infty\) would give a limit in \(\{0,1,\infty\}\), so for an interior limiting value the transformed sequence admits a convergent subsequence. Inverting one fixed representative of the permutation yields the required lift.

\subsection{The free heat equations}

Use \(G=G(z,t)=\langle\varepsilon(z) A(0)A(t)B(1)B(\infty)\rangle\). Translation and dilation eliminate derivatives at 0 and 1 in \eqref{mixed:bpz}. With \(Q=1/z+1/(z-1)\), one obtains
\[
 0=G_{zz}+QG_z-\frac{T}{P}G_t+
    \left(\frac{3/8}{z(z-1)}-\frac1{16}
               \sum_{\alpha=0,1,t}\frac1{(z-\alpha)^2}\right)G .
\]
Indeed the derivative at 1 is \(-z\partial_z-t\partial_t-3/8\), and that at 0 is \((z-1)\partial_z+(t-1)\partial_t+3/8\). The spin at infinity subtracts \(1/16\) in the dilation sum, by the reciprocal chart. Set
\[
 H=|P|^{1/2}|T|^{-1/4}G .
\]
Conjugating the last equation by \(P^{-1/4}T^{1/8}\) on the holomorphic side gives
\begin{equation}\label{mixed:lifted}
  P H_{zz}+\left(\frac{P_z}{2}-\frac{P}{z-t}\right)H_z-T H_t=0 .
\end{equation}
In detail the coefficient of the first derivative before multiplication by \(P\) is \(Q-P_z/(2P)\). After the \(P^{-1/4}\) conjugation the zero-order coefficient is \(T'/(8P)\), where \(T'=2t-1\), canceled by the \(T^{1/8}\) factor.

Locally at \(t_\tau\ne0\) put \(M=L^2T/t_\tau\). In \((u,\tau)\) variables \eqref{mixed:lifted} becomes
\[
 H_{uu}+D H_u-M H_\tau=0,\qquad
 D=-\frac{z_u}{z-t}+M\frac{z_\tau}{z_u}.
\]
Here the derivatives on \(z\) in \(D\) keep \(u,\tau\) independent. The only pole of \(D\) modulo periods is \(2/u\) at zero. At the half-period \(p\) above \(t\), \eqref{mixed:cover} gives
\(z=t+L^2T(u-p)^2/4+O((u-p)^4)\), so the two residues \(-2,+2\) cancel. At the other two finite branch points \(z_\tau\) vanishes and \(z_u\) has a simple zero. The pole at infinity on the sphere gives the stated residue at \(u=0\), since \(z_\tau/z_u=O(u)\) there. The periods give
\(D(u+1)=D(u)\) and \(D(u+\tau)=D(u)-M\). Integrating around a translated fundamental parallelogram shows \(M=4\pi i\). Hence \(t_\tau=L^2T/(4\pi i)\) identically by continuation and it never vanishes. The difference \(D-2\theta'/\theta\) is an entire elliptic function, and it vanishes by oddness.

Consequently
\begin{equation}\label{mixed:heat}
 \Psi=|\theta_1(u,\tau)|^2 H(z(u,\tau),t(\tau))
 \quad\text{satisfies}\quad
 \Psi_{uu}=4\pi i\Psi_\tau,\qquad
 \Psi_{\bar u\bar u}=-4\pi i\Psi_{\bar\tau}.
\end{equation}
These equations initially hold off the four half-periods. Set \(R=e^{-2\pi(\Im u)^2/y}\Psi=JH\). For each fixed \(\tau\), \(R\) extends real analytically on the entire torus. At each finite branch, \(|P|^{1/2}\) removes the singular factor in \eqref{mixed:spin-scalar}, and \(s\) is a holomorphic square locally in \(u\). At the pole \(z=\infty\), covariance in the reciprocal chart contributes \(|z|^{-1}\) for the scalar, and \eqref{mixed:spin-scalar} then gives \(|z|^{-1/2}\) times the regularized expansion. Thus \(J|P|^{1/2}|z|^{-1/2}\), regular with a nonzero value at zero, gives
\begin{equation}\label{mixed:boundary}
 R(0,\tau)=
  \frac{4|\theta_1'(0,\tau)|^2}{\sqrt2\,|L|^2}\,|T|^{-1/4} S(t)
  =\frac{1}{\sqrt2}|T|^{1/4}|\theta_3|^2 S(t).
\end{equation}
Use \eqref{mixed:cover} and the two fourth-power identities for the last equality.

In real fixed-period coordinates \(u=s+\tau v\) the four branch points are fixed. On each compact set of \(\tau\)'s, the expansion \eqref{mixed:spin-scalar} in a fixed isolating disk gives uniform bounds on \(R\) and its first two spatial derivatives near each of these points. Indeed the analytic vector Taylor bounds are uniform on compact separated center sets by a finite cover, and exterior spin vectors have bounded norm by the nearest-distance bound for the doubled reflected configurations. For the pole use the reciprocal chart first. Away from the branch points \eqref{mixed:heat} yields
\begin{equation}\label{mixed:fixedheat}
  4\pi i\,\partial_\tau\big|_{s,v}R
       =\left(\frac{\partial_v-\bar\tau\partial_s}{2iy}\right)^2R
           -\frac\pi y R,
\end{equation}
and the conjugate equation. To check \eqref{mixed:fixedheat}, use
\(\partial_\tau|_u=\partial_\tau|_{s,v}-v\partial_u\)
and \(\Psi=e^{2\pi yv^2}R\). Thus the two real \(\tau\)-derivatives are bounded off those fixed points, uniformly on compact boxes, which suffices for differentiation under the spatial Fourier integral. Integration by parts in space is legitimate by the fixed-\(\tau\) extension.

\subsection{Two symmetries and the integer lattice}

First \(R\) has periods \(1/2,\tau/2\). To see this, a nonzero half-period shift \(p\) acts on \(z\) by a Möbius involution \(g\) interchanging two pairs of branch values. Indeed \(z(u+p)\) is an even function of \(u\), hence a meromorphic function of \(z\) by the degree-two cover, including at branch points by the even local expansion. Its degree on the sphere is one. Here \(g(\infty)=z_p\) is finite and \(g(z)=z_p+\alpha/(z-z_p)\) with \(\alpha\ne0\). The double transposition either preserves the two same-character pairs or exchanges them, which also preserves the correlation by relabeling. Covariance gives
\[
 G(gz,t)=|g'(z)|^{-1/2}G(z,t).
\]
The four spin factors cancel since \(g^2\) is the identity and the two sites in each transposition have equal dimension, using reciprocal coordinates at infinity. By \eqref{mixed:cover}, \(|P(gz)|^{1/2}=|g'(z)||P(z)|^{1/2}\). In addition
\[
 J(u+p,\tau)/J(u,\tau)=c_p\,|z-z_p|
\]
for a positive constant \(c_p\). Indeed after taking logs and subtracting \(\log|z-z_p|\), the pole and zero cancel, and the Gaussian difference is affine on the cover. The difference is therefore harmonic and periodic, hence constant. Altogether \(R(u+p)\) is a fixed positive multiple of \(R(u)\). Squaring the translation gives a full period, proving invariance (also immediate if the function is zero).

Second let \(\gamma=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)\) be integral of determinant 1 with \(c\) even. Under \(u\mapsto u/(c\tau+e)\) the unit half-period remains the unit half-period modulo the new periods, as \(a,e\) are odd. The other two finite branches are preserved or interchanged. In the former case \(z,t\) are unchanged. In the latter case the new \(z,t\) are \((z-t)/(1-t),t/(t-1)\). In this affine change \(G\) picks up \(|1-t|^{3/4}\), and the absolute values of \(P,T\) are each divided by \(|1-t|^3\). Hence \(H\) is unchanged, and \eqref{mixed:J} gives
\begin{equation}\label{mixed:R}
 R(u/(c\tau+e),\gamma\tau)=|c\tau+e|R(u,\tau).
\end{equation}

Expand in \(e^{2\pi i(ms+nv)}\) on the spatial torus. Equation \eqref{mixed:fixedheat} gives for the coefficient \(r_{m,n}\)
\[
 4\pi i\,\partial_\tau r_{m,n}
    =\left(\frac{\pi^2(n-m\bar\tau)^2}{y^2}-\frac\pi y\right)r_{m,n}.
\]
The equation in \(\bar\tau\) has the conjugate multiplier and \(-4\pi i\) on the left. A nowhere-zero solution of both is
\(y^{-1/2}\exp(-\pi|m\tau-n|^2/(2y))\), by direct differentiation. The quotient has both derivatives zero. The half-period result removes all odd \(m\) or \(n\). Thus
\begin{equation}\label{mixed:spatial}
 R(s+\tau v,\tau)=\frac1{\sqrt y}
    \sum_{j,b\in\mathbb Z} c_{j,b}
       e^{-2\pi|j\tau-b|^2/y}\,e^{4\pi i(js+bv)}.
\end{equation}
These series converge absolutely at every fixed \(\tau\) by spatial smoothness. From \eqref{mixed:R} we have
\[
 c_{j,b}=c_{e j+c b,\,b_0j+a b}
 \quad\text{for }\gamma=\begin{pmatrix}a&b_0\\c&e\end{pmatrix},
 \quad c\ \text{even}.
\]
Indeed \(s=e s'+b_0v'\), \(v=c s'+a v'\) in new real coordinates, and the corresponding Gaussian exponent is invariant. In particular
\begin{equation}\label{mixed:indices}
 c_{j,b}=c_{j,b+j}=c_{j+2b,b}=c_{-j,-b}.
\end{equation}

\subsection{Analyticity excludes the nonconstant rows}

Write \(F(x,y)=\sqrt2 R(0,\tau)\). By \eqref{mixed:boundary}, the same-character pair regularity at \(t=0\), and \(t=16q+O(q^2)\), this is analytic in \(r^{1/2}\) for \(r=e^{-\pi y}\) near zero, uniformly on \(0\le x\le1\), with limiting value 1. More precisely the replacement of \((\sqrt{|t|},\arg t)\) by \((\sqrt r,x)\) is real analytic up to \(r=0\) in local angular charts because \(t/q\) is analytic and nonzero there. The remaining factors \(|1-t|^{1/4}|\theta_3|^2\) are regular. Thus every Fourier coefficient in \(x\) of the 1-periodic \(F\) has a convergent expansion in nonnegative half-integral powers of \(r\).

For \(j>0\) set \(\widehat c_j(k)=j^{-1}\sum_{b=0}^{j-1}c_{j,b}e^{-2\pi i k b/j}\). Rows \(j,-j\) contribute equally at \(u=0\). Fourier expansion of the periodic row, or integration of a centered Gaussian on the line, gives
\begin{equation}\label{mixed:row}
 F(x,y)=\sqrt{\frac2y}\sum_b c_{0,b}e^{-2\pi b^2/y}
     +2\sum_{j\ge1}\sum_{k\in\mathbb Z}
        \widehat c_j(k)e^{2\pi i kx}\,
                  r^{\,2j^2+k^2/(2j^2)} .
\end{equation}
Equation \eqref{mixed:indices} permits assuming \(0\le b<j\). Evaluate the individual Fourier coefficient in \eqref{mixed:spatial} at \(\tau=b/j+iy_0\), where \(y_0>0\) is fixed. Boundedness of \(R\) on this compact family gives \(|c_{j,b}|\le C(y_0)e^{2\pi j^2 y_0}\). This justifies absolute summation in \eqref{mixed:row} for \(y>y_0\), since the Gaussian sum over \(k\) costs \(O_y(1+j)\). The first row converges at every fixed \(y\) by \eqref{mixed:spatial}.

Fix \(k\ne0\). The powers \(p_j=2j^2+k^2/(2j^2)\) have no finite accumulation. If \(j\nmid k\), this power is not half-integral, since \((k/j)^2\) cannot be integral. Nor can it occur for another positive \(j'\), because equality with \(j'\ne j\) requires \(|k|=2jj'\). By uniqueness of the expansion in increasing powers, \(\widehat c_j(k)=0\) for \(j\nmid k\). Explicitly subtract the analytic series from the \(k\)-th Fourier coefficient of \eqref{mixed:row} and combine equal exponents. If a nonzero coefficient remains, divide by the smallest such power and let \(r\downarrow0\). The tail vanishes by absolute convergence at some fixed positive \(r\). Finite Fourier inversion now shows each nonzero row is constant in \(b\).

Taking \(b=1\) in the shift \(j\mapsto j+2b\) in \eqref{mixed:indices} leaves just two row constants, \(A_0\) for nonzero even \(j\) and \(A_1\) for odd \(j\). Also \(c_{0,b}=c_{2b,b}=A_0\) if \(b\ne0\). Poisson summation of the constant rows at \(u=0\) gives
\begin{equation}\label{mixed:cusp-sum}
 F(x,y)=\sqrt{2/y}\,(c_{0,0}-A_0)
   +\sum_{j,k\in\mathbb Z} A_{j\bmod 2}\,
     e^{2\pi i j kx-\pi(2j^2+k^2/2)y}.
\end{equation}
As \(y\to\infty\) the sum is \(A_0+O(e^{-\pi y/2})\), so \(A_0=1\) and then \(c_{0,0}=1\) by the exponentially small remainder in the analytic expansion of \(F\).

\subsection{The crossed cusp fixes the answer}

Take \(\tau=iy\), \(y\downarrow0\), so \(\rho=1-t\sim16e^{-\pi/y}\) and \(|\theta_3|^2\sim1/y\) by inversion. By \eqref{mixed:cross} we have \(y F(0,y)\to0\). In \eqref{mixed:cusp-sum} decompose \(A_{j\bmod2}=(1+A_1)/2+(-1)^j(1-A_1)/2\). The untwisted Gaussian double sum is asymptotic to \(1/y\). For the alternating one, direct Gaussian periodization gives
\[
 \left(\sum_j(-1)^j e^{-2\pi yj^2}\right)
 \left(\sum_k e^{-\pi y k^2/2}\right)
 =\frac1y\sum_{m,n\in\mathbb Z}
      e^{-\pi (m+1/2)^2/(2y)-2\pi n^2/y}
 \sim \frac2y e^{-\pi/(8y)} .
\]
It follows that \(A_1=-1\), proving \eqref{mixed:four} by \eqref{mixed:boundary} and \eqref{mixed:cusp-sum}. Finally
\[
 \lim_{\rho\downarrow0}\rho^{1/8}S(1-\rho)
     =2\cdot16^{-1/8}=\sqrt2 .
\]
Here the asymptotic along the imaginary axis suffices for \eqref{mixed:cross}. Thus \(K^2=\sqrt2\) and \(K=2^{1/4}\) by nonnegativity. This completes the proof including \eqref{mixed:AB-fusion}.

The same argument determines the correlation with one scalar and these four spins by \eqref{mixed:spatial} with \(c_{j,b}=(-1)^j\).

\section{The odd-charge primary constants}\label{mixed:odd}

For each sign \(D\) and positive odd \(m\), we extract a normalized
primary \(D_m\) of weights \(h_m=\bar h_m=m^2/16\), with \(D_1=D\).
Write
\[
 K_{mnp}=\langle X_m(0)Y_n(1)Z_p(\infty)\rangle .
\]
We will determine these constants from \(K_{111}=2^{1/4}\)
and prove the lattice clustering limit used for the even words.

For these coefficient arguments, the lattice proof uses the
positive disk pairing and the nearest-distance bound for an ordinary
word of length \(k\),
\(\big|\langle\prod_i D_i(z_i)\rangle\big|
 \le C_k\prod_i\min(1,\delta_i)^{-d}\), where \(\delta_i\) is the
distance to the nearest other mark. The analytic recursion itself
uses only the following sphere data for every positive odd charge.
The extracted fields must be scalar primaries, permuted with their
sign labels. Their two-chirality equations must be
\eqref{mixed:bpz} with the primary weights at the spectator sites.
The scalar collision \eqref{mixed:odd-scalar} must hold against
the other extracted primaries in finite and reciprocal charts.
Correlation functions are single-valued and real analytic on
separated configurations, and their values may be complex.

\subsection{Pure groups and coefficient tests}\label{mixed:groups}

Given distinct bounded shapes \(v_i\), put \(\lambda=s^8>0\) and write
\[
  P_k^D(z,s;v)=s^k\prod_{i=1}^k D(z+\lambda v_i).
\]
In a disk isolating the group, its vector extends real analytically in all real parameters through \(s=0\). Indeed a pure Gram kernel between two groups at independently varied parameters is the single-sign formula with one group reflected. For each choice of \(\xi_i=\pm1\) in one group, put \(M=\sum \xi_i\) and \(f_\xi(v)=\prod_{i<j}|v_i-v_j|^{\xi_i\xi_j/4}\). Its internal factor, including normalization, is
\[
                        s^{M^2} f_\xi(v).
\]
For the reflected group the exact chord identity inserts additional real analytic factors from each endpoint. Use a chart avoiding the reflection pole. All remaining distances are uniformly separated locally. This proves a jointly analytic Gram kernel on independent parameter boxes for the two slots. The vector extension follows by taking real difference quotients of each Taylor coefficient: their mutual inner products tend to the corresponding double coefficient of the kernel, yielding norm convergence by subtraction. Analytic diagonal bounds give geometric bounds on the vector coefficients, and expansion of the squared difference from the sum proves equality with the original vectors. The same reasoning applies at faces with one-sided quotients.

For any finite number of disjoint such groups of possibly different signs the *correlation* extends jointly real analytically in the parameters, including the scale faces. Indeed, in each isolating disk the exterior test word has bounded norm uniformly in the remaining positive scales. Its squared norm is a mixed spin correlation in a fixed reflected chart. The nearest-distance bound costs at most a constant times \(\lambda^{-kd}\) per group per copy, canceled by \(s^k\). Finite charts can be chosen so that all group centers and their reflections avoid the pole. Thus each real parameter admits a bounded, uniform separate complex extension with the other parameters real. To see the joint assertion, extend continuously to closed boxes by the uniform first derivative bounds, retaining separate bounds by normal families. Change each interval affinely to \([-1,1]\), then set each coordinate equal to a cosine. Shifting the integration contour in a coordinate of largest Fourier frequency gives bounds \(C e^{-\eta\max |k_i|}\) on the periodic Fourier coefficients. Evenness gives a Chebyshev series converging on a product of small complex ellipses (choose the ellipse exponent less than \(\eta\) divided by the number of variables). This proves the assertion with derivatives, including at the endpoints. The argument uses positive scales in the initial open box, before any coefficient extraction.

We will also use a two-stage version. A group at \(z\) with outer scale \(s^8\) can consist of subgroups at shapes \(v_j\) separated from one another, each with its own additional relative scale \(s_j^8\) and distinct bounded internal shapes \(v_{ji}\). In this case use points \(z+s^8(v_j+s_j^8 v_{ji})\) and normalization \(s^k\prod_j s_j^{k_j}\), where \(k_j\) are subgroup sizes summing to \(k\). All spins of this group have the same sign. The outer and inner factors in the Gram computation are then \(s^{M^2}\prod_j s_j^{M_j^2}\) times analytic factors, with \(M_j\) the subgroup charge sums. The exterior estimate uses internal nearest distances bounded below by constants times \(s^8s_j^8\) for points in subgroup \(j\). This proves the same joint extension for this two-stage version. In particular coefficients from one isolated group or its subgroups can be extracted first, even when other separated groups will also shrink.

For fixed degree \(N\) the coefficient of \(s^N\), viewed in the shape variables \(v\), lies in the finite span
\begin{equation}\label{mixed:shape}
        f_\xi(v)\,p(v,\bar v),\quad
        \deg p=(N-M^2)/8\ge0,
\end{equation}
where the degree must be integral and \(p\) is homogeneous in the two types of variables together. This follows by testing against pure exterior words and expanding the regular factors in \(\lambda\). Pure tests are dense in the closed pure subspace. To justify the vector statement, take finitely many evaluations in any open shape box that are unisolvent for the scalar span \eqref{mixed:shape}. Such evaluations span its dual since a function zero everywhere there is zero. Reconstruct using the vector values at these evaluations and test the difference against all pure words. Thus \eqref{mixed:shape} holds against arbitrary mixed exterior tests as well.

The summands in \eqref{mixed:shape} for distinct \(\xi\) modulo simultaneous reversal are linearly independent as spaces of functions. Complexify \(v_i,\bar v_i\) independently at a separated real tuple. Keep the second variables fixed and move one first variable around another, along a generator winding once around that point and zero times around all other points. The factor \(f_\xi\) acquires \(e^{2\pi i\xi_i\xi_j/8}\) and polynomials are single valued. These eigenvalues distinguish every pair product \(\xi_i\xi_j\), hence every assignment modulo reversal. Applying the corresponding polynomial projectors to a zero relation isolates each class. For one site there is just one class.

\subsection{Higher primaries and their local scalar action}

In \eqref{mixed:shape} at \(k=m,N=m^2\) project to the all-equal class. Its polynomial is a constant. Define \(D_m(z)\) by multiplying this coefficient of \(f_{(+,\ldots,+)}\) by \(2^{(m-1)/2}\). This shape functional is a fixed finite linear combination of evaluations, as above. It gives a vector in every isolating disk, compatible on all exterior tests. In pure tests the all-equal assignments have charge sums \(+m,-m\), with the multiplier making their weights \(1/\sqrt2\) each. Joint extension therefore gives precisely the neutral sum for any finite list of these fields of the same sign, with charges \(\pm m/\sqrt8\). If the positive integer charges in a correlator are \(m_i\), its factors for a choice of orientations \(\sigma_i=\pm1\) are
\[
       2^{-k/2}\prod_{i<j}|z_i-z_j|^{m_i m_j \sigma_i\sigma_j/4},
       \qquad \sum_i m_i\sigma_i=0 .
\]
For \(m=2\) the projection is just the common \(\varepsilon\), by the normalized pair definition. We use only \(m=2\) and odd \(m\) below.

The shape projection gives primary covariance also in mixed words. For a Möbius map \(g\) finite at the marks, use the new center \(g(z)\) and shapes \((g(z+\lambda v_i)-g(z))/\lambda=g'(z)v_i+O(\lambda)\). The transformed internal factors \(f_\xi\) equal the original ones times nonzero analytic factors by the chord identity, whose Taylor terms in \(\lambda\) are polynomials in the shapes. Thus lower coefficients of other sign classes cannot enter the all-equal class. The latter starts at degree \(m^2\), so only the zeroth-order rescaling matters. It gives \(|g'|^{m(m-1)/8}\) from the shape factor and \(|g'|^{m/8}\) from spin covariance. Their product is the dimension-\(m^2/8\) factor.

Likewise \eqref{mixed:bpz} persists with \(h_m\) replacing \(1/16\) at \(D_m\). Before extraction the terms for one group, after its normalization, act by
\begin{equation}\label{mixed:primary-operator}
 \frac{\partial_z}{x-z}
 +\frac{m/16+\sum_i v_i\partial_{v_i}}{(x-z)^2}
 +\sum_{\ell\ge1}\lambda^\ell
  \frac{(\ell+1)\sum_i v_i^\ell/16+\sum_i v_i^{\ell+1}\partial_{v_i}}
       {(x-z)^{\ell+2}} .
\end{equation}
Here \(\partial_z\) translates the entire group. Expansion follows from the geometric series and \(\partial_{v_i}=\lambda\partial_{w_i}\) at fixed \(\lambda\). The positive-degree terms preserve sign classes in \eqref{mixed:shape}. The logarithmic derivatives of \(f_\xi\) combine in pairs via \((v_i^{\ell+1}-v_j^{\ell+1})/(v_i-v_j)\), which is polynomial. Hence these terms do not affect the extracted all-equal part at degree \(m^2\). The shape Euler operator there gives \(m(m-1)/16\), yielding \(h_m\). The barred argument is identical. To use \eqref{mixed:bpz} with mixed groups and one scalar, extract the scalar from a separate pair first. The joint extension permits precisely the differentiations and projections just used.

We record the local rule for \(m\) odd. With spectators \(Y\) any separated list of the extracted fields at distinct points away from zero, one has, for \(\delta\to0\),
\begin{equation}\label{mixed:odd-scalar}
\begin{aligned}
 |\delta|^{m/2}\langle\varepsilon(\delta)D_m(0)Y\rangle
   &=U(\delta,\bar\delta)+|\delta|^m V(\delta,\bar\delta),\\
 U(0)&=\tfrac1{\sqrt2}\langle D_{|m-2|}(0)Y\rangle,\qquad
 V(0)=\tfrac1{\sqrt2}\langle D_{m+2}(0)Y\rangle.
\end{aligned}
\end{equation}
Here \(U,V\) are real analytic. Construct the two-field vector in a disk from two separated groups of the same sign \(D\). The scalar is independent of that sign when tested against mixed words, and the identity passes to the other coefficients by joint extension. In pure tests, opposite and equal orientations of the two charges give precisely the two terms in \eqref{mixed:odd-scalar}. After removing the internal factors all remaining factors are analytic. Each net orientation has weight \(1/2\), which accounts for \(1/\sqrt2\) relative to the normalized outgoing field. For the vector version set \(\delta=\zeta^2\). Its pure Gram kernel, including the displayed normalization on each side, is real analytic in independent square-root coordinates through zero, by the same internal factors and the reflected chord identity. The analytic vector criterion from Section~\ref{mixed:groups} applies. By pure tests and density its Taylor terms have even exponents in both \(\zeta,\bar\zeta\) or have the two exponents of the form \(m+2j,m+2k\), \(j,k\ge0\). The two classes are disjoint since \(m\) is odd, giving the indicated analytic splitting with the two stated leading vectors. Thus \eqref{mixed:odd-scalar} holds for ordinary mixed exterior words.

To extend to extracted \(Y\), apply the two-stage version of Section~\ref{mixed:groups} with one subgroup for the scalar, one for \(D_m\), and outer scale \(s^8=|\delta|\), with direction fixed in a local angular chart. After the two internal projections the normalized group is
\[
      s^{m^2+4}\langle\varepsilon(\delta)D_m(0)Y\rangle .
\]
Indeed the internal scales include the outer scale, so their degree-\(m^2,4\) coefficients supply the extra powers beyond the ordinary spin normalizations. For ordinary \(Y\) this equals \(s^{(m-2)^2}\) times \eqref{mixed:odd-scalar}. Consequently its coefficients below that degree vanish and the allowed angular polynomials at each relative degree \(8j\) are those of \(\delta^a\bar\delta^b\) with \(a+b=j\) or of \(|\delta|^m\delta^a\bar\delta^b\) with \(a+b=j-m\). The two families have opposite angular parities at fixed degree. All these coefficient identities persist under the independent projections at the exterior sites by joint analyticity. Uniform Taylor bounds on the circle imply convergence of the two recovered analytic series. The polynomial coefficients are angular Fourier coefficients, bounded by the annular Taylor bound, with at most \(2(j+1)\) coefficients at degree \(j\). This proves \eqref{mixed:odd-scalar} in the stated generality.

\subsection{The two-channel differential equation}

Write \(G(z)=\langle\varepsilon(z)X_m(0)Y_n(1)Z_p(\infty)\rangle\). By covariance a three-point function with weights \(h_i=\bar h_i\) at the three sites is its constant times \(\prod_{i<j}|z_i-z_j|^{-2(h_i+h_j-h_k)}\), with \(k\) the third site. At \(0,1,\infty\) only the constant remains. In \eqref{mixed:bpz} with the extracted weights, the derivative at 1 acts by \(-z\partial_z-\beta\), the derivative at 0 by \((z-1)\partial_z+\beta\), where \(\beta=1/4+h_m+h_n-h_p\). These follow from dilation and translation, using the reciprocal chart at infinity. The BPZ term of the site tending to infinity vanishes after that site's normalization by regularity in the reciprocal chart. Thus
\begin{equation}\label{mixed:ode}
 G_{zz}+\left(\frac1z+\frac1{z-1}\right)G_z+
 \left(\frac{\beta}{z(z-1)}-\frac{h_m}{z^2}-\frac{h_n}{(z-1)^2}\right)G=0,
\end{equation}
with the conjugate equation as well. Set
\[
 a=(2-m-n-p)/4,\qquad b=(2-m-n+p)/4,\qquad c=1-m/2,
 \qquad \Delta=c-a-b=n/2 .
\]
Writing a holomorphic solution as \(z^{-m/4}(1-z)^{-n/4}f(z)\) gives
\[
 z(1-z) f''+[c-(a+b+1)z]f'-ab f=0 .
\]
For \(F(a,b;c;z)=\sum_{j\ge0}(a)_j(b)_j z^j/((c)_j j!)\), using rising factorials, let \(f_-,f_+\) denote the two \emph{full} holomorphic solutions
\[
 \begin{split}
 f_- &= z^{-m/4}(1-z)^{-n/4} F(a,b;c;z),\\
 f_+ &= z^{ m/4}(1-z)^{-n/4} F(1+a-c,1+b-c;2-c;z).
 \end{split}
\]
Take real powers along \(0<z<1\). At 1, use the solutions \(g_-,g_+\) with leading powers \((1-z)^{\mp n/4}\), respectively, each of unit leading coefficient and with analytic factor. They are obtained by exchanging \(m,n\) and \(z,1-z\) in the preceding pair. The exponent differences \(m/2,n/2\) are nonintegral. These are genuine bases by their distinct powers and the series recurrence.

On a simply connected region along the interval, \eqref{mixed:ode} and its conjugate imply that \(G\) is a constant linear combination of \(f_i\overline{f_j}\). Indeed the invertible matrix formed from the two solutions and their derivatives gives coefficients from \(G,G_z\) whose \(z\)-derivative is zero by \eqref{mixed:ode}. The barred equation then puts each antiholomorphic coefficient in the barred two-dimensional solution space, as one sees by also differentiating in \(z\). The four products are independent by the same Wronskian test. Single-valuedness around 0 removes the off-diagonal terms since their continuation multiplier is \(-1\). The same holds at 1 in the \(g\) basis. By \eqref{mixed:odd-scalar} we get
\begin{equation}\label{mixed:channels}
 G(z)=2^{-1/2}\bigl(
 K_{|m-2|,n,p}|f_-(z)|^2+K_{m+2,n,p}|f_+(z)|^2\bigr).
\end{equation}
After multiplication by \(|z|^{m/2}\) the second leading term has the distinct radial factor \(|z|^m\) with \(m\) odd.

The connection matrix \(f_-=u g_-+v g_+\), \(f_+=U g_-+V g_+\) is
\begin{equation}\label{mixed:connection}
 \begin{array}{ll}
 u=\displaystyle\frac{\Gamma(c)\Gamma(\Delta)}
                          {\Gamma(c-a)\Gamma(c-b)},&
 v=\displaystyle\frac{\Gamma(c)\Gamma(-\Delta)}
                          {\Gamma(a)\Gamma(b)},\\[6pt]
 U=\displaystyle\frac{\Gamma(2-c)\Gamma(\Delta)}
                          {\Gamma(1-a)\Gamma(1-b)},&
 V=\displaystyle\frac{\Gamma(2-c)\Gamma(-\Delta)}
                          {\Gamma(1+a-c)\Gamma(1+b-c)} .
 \end{array}
\end{equation}
These identities follow on the real interval by Euler integration and continuation in the parameters. For \(\Re c>\Re b>0\), the series of \(F(a,b;c;z)\) follows by integrating \((1-zs)^{-a}\) against \(s^{b-1}(1-s)^{c-b-1}\) on \([0,1]\) and dividing by the beta integral. The beta value \(\Gamma(b)\Gamma(c-b)/\Gamma(c)\) follows by the sum and ratio substitution in the two gamma integrals. For \(\Re\Delta>0\) the value at 1 gives \(u\) by the same integral. The identity
\(F(a,b;c;z)=(1-z)^\Delta F(c-a,c-b;c;z)\)
follows by substitution in the equation and the normalized analytic solution at zero. Applying the first evaluation to this transformed series for \(\Re(-\Delta)>0\) gives \(v\) as the leading coefficient after division by \((1-z)^\Delta\). Both computations hold on nonempty open parameter sets. The connection coefficients are meromorphic in the parameters, as is seen by matching the two explicit series bases and their first derivatives at \(z=1/2\) (for free parameters the regular basis at 1 has third parameter \(1-\Delta\) in \(1-z\), and the other has \((1-z)^\Delta\) and parameters \(c-a,c-b,1+\Delta\)). Thus the identities continue wherever the bases are regular. Replacing \(a,b,c\) by \(1+a-c,1+b-c,2-c\) gives the second row because the extra factor \(z^{1-c}\) equals 1 at \(z=1\) and preserves the leading normalizations. Here \(c,\Delta\) are half-integers, and \(a,b,c-a,c-b\) are odd quarter-integers. Hence all the gamma arguments in \eqref{mixed:connection} are real nonintegers, all entries finite, real and nonzero by the gamma recurrence and positivity on the positive real axis.

\subsection{Recursion and uniqueness}

Vanishing of the \(g_-\overline{g_+}\) coefficient in \eqref{mixed:channels} gives the exact rule
\begin{equation}\label{mixed:recursion}
 \boxed{\displaystyle
 K_{m+2,n,p}=-\frac{uv}{UV}\,K_{|m-2|,n,p}.}
\end{equation}
Label permutation symmetry and covariance permute the three indices freely. Every desired odd index \(j\ge3\) can be obtained with \(m=j-2\), reducing \(j\) to \(|j-4|\), which is strictly smaller, including \(3\mapsto1\). Induction on the index sum thus determines the entire array by multiplying known constants by the connection ratios. The actual mixed limits give existence, so any allowed reduction order yields the same constants. Equations \eqref{mixed:connection} and \eqref{mixed:recursion} at \(m=n=p=1\) give \(K_{311}=K_{111}/4\). Formula \eqref{mixed:channels} then determines every separated one-scalar correlation with three such odd primaries.

\subsection{Sending a triple to infinity}

For a fixed finite spin word \(W\) and distinct \(a,b,c\), we prove
\begin{equation}\label{mixed:cluster}
 \lim_{R\to+\infty}\langle W X(R+a)Y(R+b)Z(R+c)\rangle
  =\langle W\rangle K_{111}|(a-b)(a-c)(b-c)|^{-1/8}.
\end{equation}
Take the lattice limit at fixed \(R\) before sending \(R\) to infinity. Use the square-lattice estimates in \cite[Corollary~3.2(a) and Proposition~3.3]{P2}. They give, respectively, a uniform dual circuit probability in an annulus of fixed aspect ratio conditional on the exterior edges, and a relative bound \(O((l/L)^\eta)\) on the effect of changing boundary conditions outside a box of radius \(L\) on events supported inside radius \(l\), for \(L/l\) and the lattice scale \(l\) sufficiently large. The latter also compares an interior event conditioned on exterior edges with its unconditioned law by the domain Markov property and averaging over exterior data.

Put the two groups of marks in fixed-size boxes about 0 and \(R\). Let \(E\) be global neutrality on each cluster. Let \(E_1,E_2\) be neutrality separately within the two induced boxes of radius \(\sqrt R\), using connections inside those boxes. All radii in this paragraph are continuum distances converted to lattice units for estimates. If each group is surrounded by a dual-open circuit within its own box and outside a fixed enlargement of the original fixed-size box, \(E=E_1\cap E_2\). Absence of the required circuit for either group costs \(O(R^{-\eta'})\) by successively conditioning in disjoint annuli of aspect ratio 4. This estimate remains true conditional on the edges in small fixed arm boxes about every mark. Both \(E\) and \(E_1\cap E_2\) require an open arm from each mark to the edge of its arm box, since a singleton mark has nontrivial character. Choose these boxes with sufficiently small fixed radii so that their large fixed dilates are disjoint. Their joint cost divided by the per-mark spin normalizations is bounded independently of large \(R\) in the mesh limit. Indeed the mixing estimate gives a constant times the product of the individual one-arm probabilities, and each is comparable to a two-point square root at its fixed radius, as in the nearest-distance estimate. Thus the normalized difference between \(\phi[E]\) and \(\phi[E_1\cap E_2]\) is \(O(R^{-\eta'})\) in limsup. The same proof for either group alone permits replacing its induced neutrality by its own global neutrality to this accuracy.

The relative bound with the arm boxes follows by peeling off one box at a time. If \(F\) is the distant failure and \(C_i\) the arm events in disjoint boxes with larger disjoint buffers, the rest of the test is exterior to the buffer of each peeled box. The upper bound is \((1+\epsilon)^k\phi(F)\prod_i\phi(C_i)\), and for the denominator use \((1-\epsilon)^k\prod_i\phi(C_i)\). Fixed small boxes relative to the buffers make \(\epsilon<1\). The comparison uses only events exterior to the relevant buffers.

Finally \(\phi[E_1\cap E_2]=(1+O(R^{-\eta/2}))\phi[E_1]\phi[E_2]\) by the relative mixing estimate with \(l=\sqrt R\) and \(L=R/3\). The arm bound keeps both normalized factors bounded. Taking the mesh limit and then \(R\to\infty\) gives the product of the two plane correlations, which proves \eqref{mixed:cluster} using the three-spin value in Section~\ref{mixed:elliptic}.

\section{A graded disk basis and reconstruction}\label{mixed:basis}

Put \(a=1/\sqrt8\). Let \(\mathcal H_D^{\rm odd}\) be the closed
span of odd words of one character \(D\) in the reflected disk
space. We identify it with the simultaneous charge and oscillator
reversal invariants in
\[
 \bigoplus_{m\in 2\mathbb Z+1}
      \mathcal F_{ma}\otimes\overline{\mathcal F}_{ma}.
\]
Each positive odd charge contributes the primary \(D_m\) and
a basis indexed by two ordered partitions. The construction uses
the single-sign law, the common stresses and the full mixed Ward
recursion at \(c=1\). The stress \(T\) is eight times the \(u^2\)
coefficient of the normalized pair of separation \(u\), and
\(\bar T\) uses the \(\bar u^2\) coefficient.

\subsection{The disk realization}

Use commuting creation variables \(a_{-j},\bar a_{-j}\), \(j\ge1\), in the space of charge \(p\) in both chiralities. A monomial with occupations \(b_j,\bar b_j\) times the unit vacuum \(|p\rangle\) has squared norm
\(\prod_j j^{b_j+\bar b_j}b_j!\bar b_j!\). Different monomials or charges are orthogonal. Take the Hilbert completion in this norm. The adjoints act on polynomials as \(a_j=j\partial_{a_{-j}}\) and \(\bar a_j=j\partial_{\bar a_{-j}}\). Give each creation variable level \(j\) in its own chirality. Set \(a_0=\bar a_0=p\).

For distinct \(z_i\) in the unit disk and \(q_i=a\xi_i\), put \(p=\sum_i q_i\) and define
\begin{equation}\label{mixed:coherent}
 \begin{split}
 C(z,q)&=\prod_{i<j}|z_i-z_j|^{2q_iq_j},\\
 B(z,q)&=C(z,q)\exp\left(
     \sum_{j\ge1}\frac{\sum_i q_i(z_i^j a_{-j}+\bar z_i^j\bar a_{-j})}{j}
                       \right)|p\rangle,\\
 B_D(z)&=2^{-k/2}\sum_{\xi\in\{\pm1\}^k}B(z,a\xi).
 \end{split}
\end{equation}
For a linear combination \(U\) of creations, the norm squared of \(\exp(U)|p\rangle\) is \(\exp(\|U|p\rangle\|^2)\), by the monomial norms. Here \(\|U|p\rangle\|^2\le 2(\sum_i |q_i|)^2\sum_{j\ge1}\max_i|z_i|^{2j}/j\), which is finite. These estimates give locally uniform convergence and analytic dependence on smaller disks by complexifying \(z_i,\bar z_i\) independently.

For equal total charges the inner product of \(B(z,q)\) and \(B(w,q')\) is
\[
       C(z,q) C(w,q')\prod_{i,l}|1-\bar z_i w_l|^{-2q_iq'_l}.
\]
This follows by summing each oscillator exponential. In the spin reflection formula assign the first word charges \(-q_i\) at \(1/\bar z_i\). Neutrality requires equal totals. The reflected internal factors, cross factors and spin metrics at \(i\) leave a power of \(|z_i|\) equal to
\(-2q_i(p-q_i)+2q_i p-2q_i^2=0\).
The remaining expression is exactly the inner product above, with a site at zero covered by continuity. Hence \eqref{mixed:coherent} extends to an isometry of the full single-character space into the direct sum over \(p/a\in\mathbb Z\). Odd words have odd \(p/a\), and reversal of all charges and both families of creation variables leaves the sum invariant. Under the normalized dilation \(z_i\mapsto t z_i\), \(0<t<1\), with factor \(t^{kd}\), each charge and bidegree \((l,\bar l)\) acquires the factor \(t^{p^2+l+\bar l}\) by \eqref{mixed:coherent}.

\subsection{Local coefficients and independent exterior tests}\label{mixed:local}

In a translated unit disk let \(c\) denote its center. With distinct bounded shapes \(v_i\) and \(s>0\), use the normalized word
\[
            P_k^D(c,s;v)=s^k\prod_{i=1}^k D(c+s^8v_i).
\]
In \eqref{mixed:coherent} use coordinates relative to \(c\). Set \(M=\sum_i\xi_i\) and \(f_\xi(v)=\prod_{i<j}|v_i-v_j|^{\xi_i\xi_j/4}\). The normalization and internal factors give exactly \(s^{M^2}f_\xi(v)\). Thus the vector has a norm-convergent Taylor expansion through zero. Its degree \(N\) coefficient is a sum of the terms
\begin{equation}\label{mixed:osc-coeff}
 2^{-k/2} f_\xi(v)
 [t^{(N-M^2)/8}]
 \exp\left(\sum_{j\ge1}\frac{t^j}{j}
         \sum_i q_i(v_i^j a_{-j}+\bar v_i^j\bar a_{-j})\right)|Ma\rangle ,
\end{equation}
omitting nonintegral or negative indices. Each coefficient is a finite oscillator polynomial in the closed image, by taking norm difference quotients of the vectors at positive scales. The same analytic statement holds for several separated groups of the same character inside this disk, each with its own scale. All cross factors are regular and nonzero near the given separated centers, and applying the preceding norm estimates on compact smaller disks proves local uniformity. A group in a smaller isolating disk can also be treated using a fixed translation and rescaling, with the spin metric factors.

The joint group analyticity of Section~\ref{mixed:odd} applies to disjoint primary groups and normalized stress pairs, using \(r=s^8\) for the latter. On compact separated contours a finite cover gives uniform Taylor bounds, so scale extractions, center derivatives and contour integration commute.

For each \(\xi\) the shape dependence in \eqref{mixed:osc-coeff} is \(f_\xi\) times a polynomial of degree \((N-M^2)/8\) in \(v,\bar v\). These spaces are linearly independent for different \(\xi\) modulo simultaneous reversal. In a relation, complexify \(v,\bar v\) separately. With the latter fixed, move one \(v_i\) around \(v_j\) once with no other winding. This multiplies each term by \(e^{2\pi i\xi_i\xi_j/8}\). Projections onto the two distinct eigenvalues isolate each pair product and hence each class. For \(k=1\) there is just one class. Any desired linear functional on the resulting finite-dimensional shape space can be implemented by finitely many evaluations in any open separated shape box, since such evaluations separate functions.

For \(k=m\) odd and \(N=m^2\), take the coefficient of the all-equal \(f_\xi\) and multiply by \(2^{(m-1)/2}\). The polynomial for that class is constant. This is the insertion \(D_m(c)\) in the stated convention. Equation \eqref{mixed:osc-coeff} gives its vector
\[
                  V_m=2^{-1/2}(|ma\rangle+|-ma\rangle).
\]
It holds against arbitrary ordinary exterior spin tests by isometry into the pure space and its inclusion in the mixed disk space. Further separated group coefficients may then be taken by the joint analyticity just proved.

\subsection{Stress contours give the oscillator modes}\label{mixed:contour-action}

Use the center as origin. For each \(n\ge1\), insert
\begin{equation}\label{mixed:contours}
 \mathcal L_{-n}=\frac{1}{2\pi i}\oint_{|w|=\rho}w^{1-n}T(w)\,dw,
 \qquad
 \overline{\mathcal L}_{-n}=-\frac{1}{2\pi i}
              \oint_{|w|=\rho}\bar w^{1-n}\bar T(w)\,d\bar w,
\end{equation}
both on a counterclockwise circle strictly inside the disk enclosing the existing group. A product uses nested circles, outermost on the left. Each stress here uses the character of the disk. On these vectors \eqref{mixed:contours} acts in oscillator coordinates by
\begin{equation}\label{mixed:modes}
 L_{-n}=p a_{-n}+\tfrac12\sum_{j=1}^{n-1}a_{-j}a_{-(n-j)}
                         +\sum_{j\ge1}a_{-(n+j)}a_j,
\end{equation}
and its barred counterpart.

First keep every interior site distinct and uncollapsed. For each term \(B(z,q)\) of \eqref{mixed:coherent}, use the two sites at \(w\pm u/2\) of the normalized stress pair. Equal charges there contribute a factor \(r^{1/2}\) times a series in \(u,\bar u\), and give zero in the order \(r^2\) harmonic. For opposite charges \(\sigma a,-\sigma a\) the pair's internal factor is canceled. The logarithm of the remaining additional factors, including the coherent exponential, is odd under \(u\mapsto -u\). Its linear term in \(u\) is
\[
            \sigma a u\left(\sum_{j\ge1}a_{-j}w^{j-1}
                                    +\sum_i\frac{q_i}{w-z_i}\right).
\]
Indeed the interaction with site \(i\) gives the holomorphic logarithm of \((w+u/2-z_i)/(w-u/2-z_i)\) times \(\sigma a q_i\), and the creations use the difference of the two site powers. The conjugate variable terms cannot contribute to \(u^2\). Averaging the two opposite assignments with coefficients \(1/2\) and multiplying the \(u^2\) coefficient by 8 therefore gives
\begin{equation}\label{mixed:stress-coherent}
       \frac12\left(\sum_{j\ge1}a_{-j}w^{j-1}
                         +\sum_i\frac{q_i}{w-z_i}\right)^2 B(z,q).
\end{equation}
All extractions are in the analytic pure disk vector of Section~\ref{mixed:local} and can be computed one monomial at a time.

On the circle, the rational sum in \eqref{mixed:stress-coherent} is
\(p/w+\sum_{j\ge1}(\sum_i q_i z_i^j)w^{-j-1}\).
The moment \(\sum_i q_i z_i^j\) is the eigenvalue of \(a_j\) on the coherent vector. Thus the coefficient of \(w^{n-2}\) in \eqref{mixed:stress-coherent} is exactly \eqref{mixed:modes} on that vector. At \(n=1\) the middle sum is empty. This proves the claim for ordinary interior words, and conjugation gives the other chirality.

For nested circles leave all inner stresses as normalized pairs of small positive separation and the primary as an ordinary shrinking group. Apply the outer contour calculation first. Each output monomial of \eqref{mixed:modes} involves only finitely many input coordinates, all of left level smaller by \(n\) and of the same charge and right level. Thus each coordinate identity passes through every inner coefficient extraction and contour integration by Section~\ref{mixed:local}. Induction gives exactly the ordered products of \eqref{mixed:modes} applied to \(V_m\). The norm vectors exist by the analytic pure group construction independently of this coordinate computation. The calculation uses only finitely many input coefficients per output coordinate.

The same coefficient argument at \(w^{-n-2}\) for \(n\ge0\), with contour weight \(w^{n+1}\), gives
\[
 L_0=p^2/2+\sum_{j\ge1}a_{-j}a_j,\qquad
 L_n=p a_n+\tfrac12\sum_{j=1}^{n-1}a_j a_{n-j}
                    +\sum_{j\ge1}a_{-j}a_{n+j}\quad(n>0).
\]
Each output coordinate still uses only finitely many inputs. On polynomials \(L_n^*=L_{-n}\) as a matrix identity. These are the \(c=1\) Virasoro modes directly. Indeed the oscillator relations give \([L_k,a_j]=-j a_{k+j}\) for all integers. Thus \([L_k,L_l]-(k-l)L_{k+l}\) commutes with every oscillator, so on a fixed charge it is scalar by applying the annihilators to its action on the vacuum and then commuting it through the creations. Its level shift makes it zero unless \(l=-k\). For \(k>0\) the remaining scalar is
\[
 \|L_{-k}|p\rangle\|^2- k p^2
   =\tfrac12\sum_{j=1}^{k-1}j(k-j)=\frac{k^3-k}{12}
\]
by \eqref{mixed:modes} and the monomial norms. The two chiralities commute.

\subsection{A basis at every odd charge}\label{mixed:partition-basis}

On the \(p=ma\) summand write \(a_{-j}=\sqrt2\,x_j\), so \(a_j=(j/\sqrt2)\partial_{x_j}\). Then \eqref{mixed:modes} gives
\begin{equation}\label{mixed:integral-basis}
 2L_{-n}=m x_n+2\sum_{j=1}^{n-1}x_jx_{n-j}
                      +2\sum_{j\ge1}j x_{n+j}\partial_{x_j}.
\end{equation}
For an ordered partition \(\lambda=(\lambda_1\ge\cdots\ge\lambda_k)\) of \(l\), apply the product of \(2L_{-\lambda_i}\) to 1. This is a polynomial with integer coefficients of weighted degree \(l\). For odd \(m\), reduction modulo two gives just \(\prod_i x_{\lambda_i}\). Hence the square coefficient matrix indexed by partitions has odd determinant. The polynomials form a basis over \(\mathbb C\), including the empty product at level zero. The same holds on the right and the tensor products span each bidegree.

The simultaneous reversal interchanges \(p\) and \(-p\) and commutes with \eqref{mixed:modes}, since each term has two factors changing sign. Projection onto the \(p>0\) summand identifies the invariant subspace of each charge pair with this positive summand up to the fixed norm factor. Consequently the corresponding partition products on \(V_m\) form a basis of the invariant bidegree spaces. By Section~\ref{mixed:contour-action} all these vectors lie in the image of the odd disk space. Their finite span is dense in the invariant subspace, proving surjectivity since the isometric image is closed. In particular \emph{each fixed coefficient} \eqref{mixed:osc-coeff} of an odd word is a finite linear combination of contour descendants with coefficients obtained by finite matrix inversion.

The positive modes kill \(V_m\), with \(L_0,\bar L_0\) eigenvalues \(m^2/16\). At any nonzero bidegree in its charge pair, a vector killed by all positive modes in both chiralities would be orthogonal to every partition product there by adjointness. Thus this charge pair has a single primary line.

\subsection{Stress recursion for the extracted primaries}\label{mixed:primary-ward}

We need the Ward recursion with \(D_m\) at a site in place of ordinary spins. Apply the mixed recursion with a stress at \(w\) and all primary groups still at positive scales. For a normalized group at \(c+s^8 v_i\), \(1\le i\le m\), the sum of its ordinary spin terms acts by
\[
 \frac{\partial_c}{w-c}
 +\frac{mh+\sum_i v_i\partial_{v_i}}{(w-c)^2}
 +\sum_{b\ge1}\frac{s^{8b}}{(w-c)^{b+2}}
        \sum_i\left((b+1)h v_i^b+v_i^{b+1}\partial_{v_i}\right).
\]
Here \(\partial_c\) translates the group, and the other derivatives use \(\partial_{v_i}=s^8\partial_{z_i}\). The expansion is the operator in \eqref{mixed:primary-operator} and converges locally at separated sites. The shape classes of Section~\ref{mixed:local} also hold with other stresses present, by first testing on ordinary exterior words and then taking their pair coefficients.

Each shape operator with \(b\ge1\) preserves the sign class, increasing polynomial degree by \(b\). In fact its contribution from differentiating \(f_\xi\) divides by \(v_i-v_j\) only in the combination \((v_i^{b+1}-v_j^{b+1})/(v_i-v_j)\), a polynomial. Thus those operators cannot contribute to the all-equal class at order \(m^2\), since that class first occurs at that order. Its holomorphic shape Euler eigenvalue there is \(m(m-1)/16\). The projected contribution of \eqref{mixed:primary-operator} is
\[
                      \frac{\partial_c}{w-c}
                         +\frac{m^2/16}{(w-c)^2}.
\]
The barred calculation is identical. Other stress terms in the recursion commute with the projection, including the central term deleting a stress. Joint analyticity justifies the calculations also after the projections for other separated groups. Hence every correlation of three extracted primaries and any finite number of separated stresses is determined by the full mixed Ward recursion starting with
\begin{equation}\label{mixed:three-primary}
 K_{mnp}\,\prod_{i<j}|c_i-c_j|^{-2(h_i+h_j-h_k)}, \qquad
 (h_1,h_2,h_3)=(m^2,n^2,p^2)/16,
\end{equation}
where \(k\) is the remaining index. Integrating on the chosen disjoint or nested contours determines every triple of the basis descendants of Section~\ref{mixed:partition-basis}.

\subsection{Reconstructing an arbitrary spin correlation}

A nontrivial total character forces the expectation to vanish by the color rule. Trivial total character means that the three multiplicities have the same parity. For odd length, each is therefore positive and odd. Choose three centers \(c_D\) at pairwise distances greater than 2 and work in their translated unit disks. For fixed distinct shapes within each character consider
\[
 H(s_X,s_Y,s_Z)=
        \left\langle\prod_{D=X,Y,Z}P_{k_D}^D(c_D,s_D;v^D)\right\rangle .
\]
This function is jointly real analytic at the origin by Section~\ref{mixed:local}. Write \(b^D_{N,\alpha}(v^D)\) for the expansion of the degree \(N\) vector \eqref{mixed:osc-coeff} in the contour basis \(\mathcal D_\alpha^D\) of Section~\ref{mixed:partition-basis}, indexed by a positive odd charge and two partitions. Then
\begin{equation}\label{mixed:reconstruct}
 [s_X^{N_X}s_Y^{N_Y}s_Z^{N_Z}]H
   =\sum_{\alpha,\beta,\gamma}
       b^X_{N_X,\alpha} b^Y_{N_Y,\beta} b^Z_{N_Z,\gamma}
       \big\langle\mathcal D_\alpha^X(c_X)
         \mathcal D_\beta^Y(c_Y)\mathcal D_\gamma^Z(c_Z)\big\rangle .
\end{equation}
All sums in a fixed coefficient are finite. The bracket on the right uses separated primary and stress extractions followed by the integrals in \eqref{mixed:contours}.

Here is the justification of \eqref{mixed:reconstruct}. With \(s_Y,s_Z>0\) fixed, the normalized exterior word is a bounded linear test on the \(X\) disk. Apply the vector equality there for \([s_X^{N_X}]\) to obtain a finite sum of the \(X\) contour insertions against this exterior word. Each term is analytic through the remaining scale faces by Section~\ref{mixed:local}, so the coefficients in \(s_Y,s_Z\) can be taken on that identity. For replacing the \(Y\) coefficient in a term, first leave the \(X\) primary and all its stresses as ordinary normalized groups at positive scales and keep \(s_Z>0\). The \(Y\) vector equality applies against that ordinary exterior word. Now take the \(X\) shape and stress coefficients on both sides and integrate, interchanging these operations with the \(Y\) coefficient by joint analyticity. The same argument replaces \(Z\), starting with both previous disks uncollapsed. This proves \eqref{mixed:reconstruct} using only bounded ordinary tests and finite coefficient operations.

Equations \eqref{mixed:osc-coeff}, \eqref{mixed:modes}, \eqref{mixed:integral-basis}, \eqref{mixed:three-primary} and \eqref{mixed:reconstruct} determine the convergent Taylor germ, including its shape dependence. The simultaneous scale analyticity of Section~\ref{mixed:groups} gives convergence for the actual correlations. On a nonempty open set of separated positions, take positive scales sufficiently small and shapes in small open boxes, and divide by \(\prod_D s_D^{k_D}\). This determines the ordinary correlation there. The ordered configuration space of distinct finite points in the plane is connected, since points may be moved one at a time through the complement of a finite set via auxiliary positions. Real analyticity of the actual mixed correlations therefore gives the unique continuation to all separated positions. Values at infinity follow by covariance.

Finally for a word \(W\) of even length and any fixed distinct \(u,v,w\), the distant-triple limit gives
\[
 \langle W\rangle=
    \frac{|(u-v)(u-w)(v-w)|^{1/8}}{K_{111}}\,
       \lim_{R\to+\infty}
          \langle W X(R+u)Y(R+v)Z(R+w)\rangle .
\]
The denominator is nonzero. This reconstructs every even correlation from odd ones and completes the proof. By linearity the result includes all centered one-color observables at separate sites and, by the Ward recursion, their separated stress insertions. The basis statement concerns odd words of a single character.

\subsection{Sufficient conditions for comparison on the sphere}

The reconstruction on a comparison sphere has a finite-coefficient
form. It suffices that the pure-group coefficients of
\eqref{mixed:osc-coeff} agree as finite-grade states in mixed
tests, with the stress actions \eqref{mixed:modes} and their barred
counterparts. The full mixed Ward recursion and the odd primary
constants then determine each coefficient of
\eqref{mixed:reconstruct}. The normalized three-group series
must converge locally, and separated correlations must be real
analytic with the same character selection rule. To pass from the
odd words to all words it suffices to have the clustering limit
\eqref{mixed:cluster}.

Here are precise sufficient convergence conditions for this use
of group expansions. Suppose a sphere theory has absolute
simultaneous sewing over both output weights for disjoint disks,
as in \cite[Definition~1.7(3) and Equation~(1.13)]{HK}, with
finite-dimensional grade projections. For a pair at \(s,0\)
the output of bidegree \((p,q)\) carries the monomial
\(s^{p-h_1-h_2}\bar s^{q-\bar h_1-\bar h_2}\). A moving separated
spectator can be included as a singleton group, whose translation
carries nonnegative integral powers of its displacement and
conjugate. Choose slightly larger positive radii still satisfying
the strict disk inequalities. Absolute summability at these
radii bounds the series on smaller disks, including any fixed
number of derivatives after regularization, because derivative
factors polynomial in the degrees are absorbed by the radius
margins. In \eqref{mixed:odd-scalar} the chiral offsets differ
by \(m/2\), a noninteger, so the two families of terms are
distinct and separately convergent. For \(m=1\) the substitution
\(s=\zeta^2\) gives the spatial bounds in
\eqref{mixed:spin-scalar}. The vacuum and scalar offsets likewise
give the angular expansion at the same-sign cusp. One first takes
a finite chart at infinity, and a finite cover gives uniform
bounds over compact elliptic parameter sets.

At three pure-group centers the normalization \(s_D^{k_D}\)
with physical scale \(s_D^8\) gives \(s_D^{8(p+q)}\) on each
output grade. Each desired coefficient uses finitely many
grades. Indeed the pure oscillator spectrum has joint weights
\(m^2/16+n,m^2/16+\bar n\) with integral charge \(m\) and
nonnegative integral levels. A fixed power therefore permits only
finitely many triples \((|m|,n,\bar n)\). Absolute convergence is applied to the original
grade series, and the basis change is performed at fixed degree.
For clustering, dilate the fixed word and the translated triple
by \(1/R\). The marks are now in two shrinking groups about 0
and 1. The external scaling factors cancel the input weights
in each group expansion, leaving \(R^{-\Delta_1-\Delta_2}\)
for the two output dimensions. When the vacuum is unique at
dimension zero, with positive dimensions in the other grades,
absolute convergence at one sufficiently large \(R_0\) dominates
the sum for \(R\ge R_0\). The vacuum terms give the product
in \eqref{mixed:cluster}. These sufficient conditions use vacuum
tests of finite-grade states and ordinary absolute convergence.

%% file: orb.tex
\section{Comparison with the diagonal orbifold}
\label{orb:compare}

Put \(a=1/\sqrt8\), \(L=8a\mathbb Z\) and \(V=V_L^+\), the fixed
subalgebra of the rank-one lattice VOA under inversion. We use the
charge-conjugation full field algebra
\begin{equation}
 \mathcal F=\bigoplus_b M_b\otimes M_b',
 \label{orb:reference}
\end{equation}
where the prime denotes the restricted contragredient on the right.
Sphere amplitudes are the vacuum projections of the full products.
We take the spin and scalar conclusions of
Sections~\ref{mixed:elliptic}, \ref{mixed:odd} and \ref{mixed:basis}
in their stated normalizations. In particular \(d=1/8\), \(h=1/16\),
and the common scalar \(\varepsilon\) has weights \((1/4,1/4)\).

The following chiral inputs fix the reference and the sewing used below.
Dong--Nagatomo \cite{DN}, Section~5.1 and Theorem~5.13, give the simple
modules at squared lattice length \(8\). Abe \cite{AbeF}, Proposition~2.8(i),
Table~1 and Theorem~3.4 with (1.1), give self-contragredience, the top
weights and multiplicity-free fusion at \(k=4\). The rank-one simplicity
and CFT grading are those of \cite{DN}, Proposition~2.3 and
Section~5.1. The vacuum VOA is self-contragredient, and the nonvacuum
simples have positive lowest weights. We use \(C_2\)-cofiniteness
and complete reducibility of nonnegatively gradable weak modules
from \cite{AbeR}, Theorems~7.1(2) and 7.7. Under these hypotheses,
Huang's tensor category \cite{HuangR}, Sections~1--2 and
Theorem~4.6, is semisimple and rigid. Its product-to-iterate
basis change is the continuation of intertwiners on the overlap of
the two sewing regions, with independent external states.

For the same inputs, Huang--Kong \cite{HK}, Theorems~3.4 and 3.8
and the product formula preceding Theorem~3.8, give the canonical
products in \eqref{orb:reference}. Each output-channel tensor is
the sum of a basis of left intertwiners tensored with its dual
basis on the right. Their Definition~1.7(3), (1.13),
Proposition~2.8 and Corollary~2.9 give simultaneous absolute
convergence in the two weights after a finite-grade test, together
with continuation to separated configurations. The sum of the radii
of any two groups must be less than the distance between their centers.
Correlation functions use conjugate coordinates on the right.
In particular, the vacuum product on dual simple summands is nonzero
and pairs their tops nontrivially. This follows from the evaluation
intertwiner and its nonzero dual intertwiner in \cite{HK},
Lemmas~3.1 and 3.5.

The labels \(1,J,P_+,P_-\) denote the vacuum,
\(V_L^-\), and \(V_{4a+L}^{\pm}\) of weights \(0,1,1,1\),
respectively. Write \(U_r=V_{ra+L}\big|_V\) for \(r=1,2,3\) and
write \(E=U_2\), with respective weights \(1/16,1/4,9/16\).
The twist labels \(T_i^+,T_i^-\) have respective weights \(1/16,9/16\)
for \(i=1,2\). Every top is one-dimensional. We label the corresponding
bulk summands by the same letters. The Klein grading has neutral labels
\(1,J,P_\pm,E\) and three nontrivial pairs
\[
 (U_1,U_3),\qquad (T_1^+,T_1^-),\qquad (T_2^+,T_2^-).
\]
In particular the product of two distinct spin labels is the sum of the
two labels of the third pair. These facts follow from \cite{AbeF},
Theorem~3.4(ii)--(vi) and (1.1). The fusion graph of \(U_1\) within
the seven untwisted labels has exactly the unoriented edges
\begin{equation}
 1-U_1,\quad J-U_1,\quad U_1-E,\quad E-U_3,\quad
 U_3-P_+,\quad U_3-P_-.
 \label{orb:tree}
\end{equation}
This is a tree.

\begin{lemma}
Suppose two sphere algebras close on the same multiplicity-one
diagonal sum of self-dual simple modules on a fusion-closed set in
a common rigid semisimple chiral category. Assume their products
factor into chiral intertwiners and satisfy sewing, the unit law
and the common chiral actions. Let \(x\) be a simple in the set
whose vacuum coefficient is nonzero in both algebras. Suppose
fusion by \(x\) is multiplicity free and its component containing
the vacuum is a tree. Normalize the identification of \(x\) by
matching its vacuum product. Then one can identify the other
modules of this component so that insertion of any state in \(x\)
on any of them agrees in the two algebras.
\label{orb:diagonallemma}
\end{lemma}

\begin{proof}
Fix an input module \(b\) in the component and compare the maps from
\(x,x,b\) to \(b\). Use arbitrary homogeneous external states on both
chiralities and arbitrary homogeneous dual output tests in
\(z_1>z_2>z_1-z_2>0\). On each side let \(s_c,\widetilde s_c\) be
the product-channel basis, indexed by the summands of \(x\otimes b\).
Let \(t_j,\widetilde t_j\) be the iterate-channel basis for fusing the
two \(x\)'s first, with vacuum index \(0\) in both. Put
\(s_c=\sum_j F_{cj}t_j\) and
\(\widetilde s_c=\sum_j G_{cj}\widetilde t_j\).
Independence of the two chiral external vectors and tests gives an
identity of block tensors. To see this at fixed separated
coordinates, vary the external states through their translation
descendants. These tests give all Taylor coefficients in the two
independent sets of chiral variables. They separate the block
germs, so the identity holds on the spaces of blocks. In the product channel its coefficient
matrix is \(D=\operatorname{diag}(d_c)\). In the iterate channel it
is \(F^{\mathsf T}DG\). The column indexed by the right vacuum has
only its left vacuum entry \(v\), which is common and nonzero by
normalization and the unit action on \(b\). Consequently
\begin{equation}
 d_cG_{c0}=v(F^{-1})_{0c}.
 \label{orb:vacuumcolumn}
\end{equation}
The vacuum iterate is unique even if other iterate channels have
multiplicity.

Under rigidity,
\(\operatorname{Hom}(x\otimes(x\otimes b),b)\) identifies with
\(\operatorname{End}(x\otimes b)\) by bending the outer \(x\)-leg.
The vacuum map becomes a nonzero scalar times the identity by the
triangle identity. A channel given by \(q_c(1_x\otimes p_c)\), with
\(p_c:x\otimes b\to c\) and \(q_c:x\otimes c\to b\), becomes
\(\widehat q_c p_c\), a nonzero multiple of the projector onto \(c\).
The expansion of the vacuum map in the \(s_c\)'s therefore has every
coefficient nonzero. Equation \eqref{orb:vacuumcolumn} now fixes
every \(d_c\) to the same nonzero value in the two algebras.

In fixed intertwiner bases \(d_c\) is the product of the insertion
constants on \(b\to c\) and \(c\to b\). Let \(r_{bc}\) be the ratio
of the second algebra's insertion constant to the first. Then
\(r_{bc}r_{cb}=1\). Rescale the identification from the first algebra
to the second by \(\lambda_1=1\) and
\(\lambda_c=\lambda_b r_{bc}\) along each path directed away from
the vacuum. The unique paths in the tree make the rescaling
consistent. Creation gives \(r_{1x}=1\). The rescaled identification
intertwines every \(x\)-insertion, as asserted.
\end{proof}

The lemma compares all \(x\)-word coefficient vectors. It also
compares an extracted field applied to any incoming state in the
component, by sewing its defining cluster against that state and
extracting coefficients. The subspace generated with all
\(x\)-states and the chiral actions is a chiral submodule. If it
contains \(b\), each adjacent simple \(c\) occurs in it by the
nonzero insertion and multiplicity-one semisimplicity. Thus the
whole tree is generated in this sense.

\subsection{The untwisted realization}

Use a direct sum of left and right oscillator tensor products with
charges
\begin{equation}
 \Gamma=\{((n+4w)a,(n-4w)a):n,w\in\mathbb Z\},
 \qquad \eta(g,g')=(-1)^{w n'},
 \label{orb:chargelattice}
\end{equation}
where \(g'\) has coordinates \((n',w')\). The ground state \(e_g\)
with \(g=(p,\bar p)\), inserted at \(z\) on the ground ket
\(e_{g'}\) with \(g'=(p',\bar p')\), gives
\begin{equation}
 \eta(g,g') z^{pp'}\bar z^{\bar p\bar p'}
 \exp\!\left(\sum_{j>0}
  \frac{p z^j a_{-j}+\bar p\bar z^j\bar a_{-j}}{j}\right)e_{g+g'} .
 \label{orb:groundproduct}
\end{equation}
On descendants put the annihilation exponential to the right of the
creation exponential, with coefficients \(-p z^{-j}/j\) and
\(-\bar p\bar z^{-j}/j\). Oscillator fields are the corresponding
normally ordered products of divided derivatives of the currents
\(j(z),\bar j(\bar z)\). These have current-current contraction
\((z-v)^{-2}\) and current-charge contraction \(p/(z-v)\) on the left,
and their right analogues.

For clarity, these formulas supply the sewing required for
Lemma~\ref{orb:diagonallemma}. Commuting the exponentials gives
\((1-z_j/z_i)^{p_i p_j}\) and its right counterpart. The zero modes
restore powers of the differences. The ordered cocycle is the
product over pairs, including the incoming charge. Its commutator is
\((-1)^{nw'+wn'}\), the exchange phase from opposite half turns
on the two chiralities, and full windings are trivial. Grouping
charges preserves the ordered cocycle by bimultiplicativity.
Expanding each cross difference at the group centers uses the
logarithm series with displacement ratio of modulus less than
one because the sum of radii is less than the separation.
Current contractions expand by differentiated Taylor series.
Finite oscillator insertions and finite-grade tests add only
finitely many differentiated factors. These absolutely
convergent expansions give identical products and iterates on the
overlap. The chiral insertion identities follow by taking residues
of these local expansions. The powers for each purely chiral
lattice insertion are integral, so the residue identity is the
intertwiner identity in each factor. The conformal vectors are
the two normally ordered squares of currents divided by two,
of central charge one, and simultaneous charge and oscillator
inversion preserves the formulas.

The purely chiral lattices are both \(L\). The two charge residues
coincide modulo \(8a\). On residue \(r\) the two charges can be written
\(((r+8j)a,(r+8k)a)\), with \(n=r+4(j+k)\), \(w=j-k\).
The left and right lattice shifts have coordinates \((4,1)\)
and \((4,-1)\) in \eqref{orb:chargelattice}. Their signs
\((-1)^r\) are removed by rephasing the kets by \((-1)^{rw}\).
The shifts generate the residue and its oscillator tensor product
over the two chiral lattice algebras. Simultaneous inversion swaps
opposite residues. On residues \(0,4\) it is the tensor of ordinary
sign inversions, retaining the equal parities. The fixed algebra
therefore has exactly the seven untwisted diagonal summands in
\eqref{orb:tree}, each once.

Apply Lemma~\ref{orb:diagonallemma} to this fixed algebra and the
untwisted subalgebra of \(\mathcal F\), with \(x=U_1\). Choose
\(X=(e_{(a,a)}+e_{(-a,-a)})/\sqrt2\) in the fixed algebra.
For \(N\) copies of \(X\) on the vacuum the ket is
\begin{align}
 2^{-N/2}\sum_{\sigma_i=\pm1}
 &\prod_{i<j}|z_i-z_j|^{\sigma_i\sigma_j/4}
 \nonumber\\[-1ex]
 &{}\times
 \exp\!\left(a\sum_{k>0}
  \frac{\sum_i\sigma_i(z_i^k a_{-k}+\bar z_i^k\bar a_{-k})}{k}\right)
 e_{(a\sum_i\sigma_i,a\sum_i\sigma_i)} .
 \label{orb:pureket}
\end{align}
Vacuum projection keeps charge and oscillator degree zero.
In particular the two-point function is \(|z|^{-1/4}\).
Define \(X_m=(e_{(ma,ma)}+e_{(-ma,-ma)})/\sqrt2\) for positive
odd \(m\) and write \(\varepsilon=X_2\) for the corresponding
charge-two scalar. With exactly \(m\) insertions only the two constant
orientations contribute to the charge-\(m\) ground line, with
coefficient \(2^{(1-m)/2}\prod_{i<j}|z_i-z_j|^{1/4}\).
This is the charge projection in the shape extraction of
Section~\ref{mixed:basis}, including when a different charge family
has a descendant of the same weight.

For odd \(m>0\), the two charge channels in
\(\varepsilon(z)X_m(0)\) have leading terms
\begin{equation}
 \frac{|z|^{-m/2}}{\sqrt2}X_{|m-2|},
 \qquad
 \frac{|z|^{m/2}}{\sqrt2}X_{m+2},
 \label{orb:scalaraction}
\end{equation}
respectively. The descendants of the first channel may precede
the second term in total degree. These formulas transport to
\(\mathcal F\) as product coefficient vectors. The conformal
action on the scalar follows directly from the two oscillator
representations. On a charge \(p=\pm 2a\) ket the expressions
for \(L_{-2}\) and \(L_{-1}^{\,2}\) are
\(p a_{-2}+a_{-1}^2/2\) and \(p a_{-2}+p^2 a_{-1}^2\),
respectively. They agree since \(p^2=1/2\). The right null
relation holds in the same way.

\subsection{Triality and the sphere amplitudes}

In \(V_{\sqrt2\mathbb Z}\) the weight-one axes can be written as
\(h_0,e+f,i(e-f)\), where \(h_0\) is the root current and \(e,f\)
are the root exponentials. The half turn fixing the first axis
keeps the even root charges, giving \(V_L\). The half turn fixing
the second axis acts there by inversion. Their common fixed
algebra is \(V\), and the other three eigenspaces of the Klein
group are \(J,P_+,P_-\), with tops on these three axes.
The determinant-one signed permutations of the axes preserve
the Lie brackets and extend by inner rotations. They normalize
the Klein group and permute the three eigenspaces arbitrarily
\cite[Section~4, pp.~11--12]{DG}. By
\cite[Theorem~3.4(ii)--(iv)]{AbeF}, the unique nontrivial
invertibles fixing \(U_1,T_1^+,T_2^+\) are \(J,P_+,P_-\),
respectively, with the twist indices so chosen. The induced
permutations of these three spin labels give all of \(S_3\).

For an automorphism \(g\) of \(V\) and a module isomorphism
\(f_b:M_b\to M_{gb}\) for the transported action, use
\(f_b\otimes(f_b^{-1})'\) on the full summand. The choice of scalar
in \(f_b\) cancels, so these transports compose exactly.
Conjugating the left intertwiner by the three leg transports
and the right by their inverse duals preserves their pairing
in \cite{HK}, Proposition~3.2 and (3.2). The input and output
contractions each cancel the opposing transports, and the
Virasoro operations and residue commute with the transport.
Thus the two bases remain dual in the canonical product.
The induced action fixes pointwise the scalar top of any fixed
label, since that line is a one-dimensional space tensored
with its dual. Transport \(X\) to define \(Y,Z\) in the plus
twists. The result is independent of the transport within a
stabilizer. It preserves the unit two-point and also
\(\varepsilon\), since \(E\) is the unique label of weight \(1/4\).
It follows that all three pure ket laws, all three
\eqref{orb:scalaraction} identities and the null relation
hold with this common scalar and common stress fields. Sewing
a local coefficient against arbitrary separated reference
states uses exactly the same coefficient vector, including
when some of the tests belong to twisted summands.

Write \(A,B\) for distinct spins. Consider
\(S(t)=\langle A(0)A(t)B(1)B(\infty)\rangle_{\mathcal F}\) and
\(K=\langle X(0)Y(1)Z(\infty)\rangle_{\mathcal F}\), with primary
coordinates at infinity. The Virasoro commutators, including
\(L_{-1},L_0,L_1\), give the Ward identities and primary
covariance in the reference algebra. The vacuum projection
annihilates the global generators, and the vacuum ket is invariant.
The scalar null relation therefore gives both chirality equations
of Section~\ref{mixed:elliptic}. Triality gives the two label
symmetries used there. The normalized same-spin pair starts
with the vacuum coefficient \(1\) and the common scalar at
power \(|t|^{1/2}\).

We verify the local regularity needed by the elliptic argument.
In a finite chart center a pair at \(s,0\) and put other moving
insertions in singleton groups with displacements \(u_j\).
Choose fixed positive radii with all sums of two group radii
strictly less than the corresponding center distances.
The pair term in output bidegree \((p,q)\) is a single
monomial \(s^{p-h_1-h_2}\bar s^{q-\bar h_1-\bar h_2}\)
times a coefficient. Singleton translations have integral
nonnegative powers in \(u_j,\bar u_j\). Absolute convergence
of the jointly projected sum at slightly larger positive radii
majorizes the resulting series and each finite derivative on
smaller disks, as the ratios of radii absorb every polynomial
in the degrees. For the scalar-spin pair at \(m=1\) the two
charge channels yield, after multiplication by \(|s|^{1/2}\),
\(F(s,\bar s)+|s|H(s,\bar s)\) with \(F,H\) analytic,
and \(F(0,0)\) is \(1/\sqrt2\) times the test with the spin
in place of the pair. After \(s=\zeta^2\) this is an ordinary
convergent series. For the same-spin pair the two normalized
branches have convergent angular expansions at nonnegative
half-integral radial degrees. At infinity the pair calculation
is in a reciprocal chart. A local change of coordinate
\(s'=s b(s)\) with \(b(0)\ne0\) only contributes the corresponding
nonvanishing analytic primary factors. Finite covers give
uniform derivative bounds on compact elliptic parameter sets.

At \(t=1-\rho\), \(\rho>0\), the crossed pair has lowest outputs
of dimensions \(1/8\) and \(9/8\) and then integral increments.
The top of dimension \(1/8\) is one-dimensional. Its coefficient
against the unit vacuum two-point test is \(K\), and the outside
three-point test supplies a second \(K\). Thus
\begin{equation}
 S(1-\rho)=\rho^{-1/8}\bigl(K^2+O(\rho)\bigr).
 \label{orb:crossed}
\end{equation}
This additive bound in particular gives
\(S(1-\rho)=o(\rho^{-1/4})\). The elliptic calculation of
Section~\ref{mixed:elliptic} now applies with the reference
sewing supplying the preceding regularity and
\eqref{orb:crossed} supplying the crossed bound. It gives the
same four-spin function and the same crossed leading constant
\(\lim_{\rho\downarrow0}\rho^{1/8}S(1-\rho)=\sqrt2\).
Consequently \(K^2=\sqrt2\). Choose the common sign of \(X,Y,Z\)
so that \(K=2^{1/4}\). The common sign reversal, when required,
is realized in the untwisted comparator by \((-1)^n\) in
\eqref{orb:chargelattice} and transported to the sign convention
for the other two pure families. It reverses each odd-charge
primary and leaves the scalar and the Ward actions fixed.

For positive odd \(m,n,p\), the transported \(X_m,Y_n,Z_p\)
are genuine joint primaries and the two branches
\eqref{orb:scalaraction} hold with every separated test.
Around the scalar collision their chiral exponent difference
is \(m/2\), so the two locally convergent branches have distinct
monodromy on each chirality. The same facts hold in the
\(n\)-channel. The two-channel computation of
Section~\ref{mixed:odd} thus applies. In the normalized
holomorphic bases \(f_-,f_+\) at \(0\) and \(g_-,g_+\) at \(1\),
write \(f_-=u g_-+v g_+\) and \(f_+=U g_-+V g_+\).
Single-valuedness removes the two off-diagonal terms in either
basis. The coefficient of \(g_-\overline{g_+}\) therefore gives
\[
 K_{m+2,n,p}=-\frac{uv}{UV}K_{|m-2|,n,p},\qquad
 K_{mnp}=\langle X_m(0)Y_n(1)Z_p(\infty)\rangle_{\mathcal F}.
\]
The connection coefficients specified there are real and
nonzero. Label symmetry and primary covariance allow reduction
in any index. Each odd index \(j\ge3\) reduces to \(|j-4|\).
Induction from \(K_{111}\) matches the entire array.

Every odd word with neutral total character splits into three
pure groups, each with positive odd length \(k_D\) for
\(D\in\{X,Y,Z\}\). Use the three separated centers and shapes
of Section~\ref{mixed:basis}. With scale \(s_D^8\) at center
\(c_D\) and normalization \(s_D^{k_D}\), a group coefficient
of bidegree \((p,q)\) has power \(s_D^{8(p+q)}\). At every
fixed power its finite coefficient vector is given by
\eqref{orb:pureket} and transport. Its expansion in the two
stress partition bases is therefore the same as in
Section~\ref{mixed:basis}. The Ward recursion and the matched
primary constants give agreement of the resulting finite
trilinear coefficients. The original projected group
expansions converge absolutely by sewing, so coefficient
agreement gives moment agreement for small positive scales.
Varying the shapes in open boxes gives a nonempty open set of
separated configurations. Each ordered configuration space of
distinct plane points is connected, and real analyticity gives
agreement on all of it. Nonneutral words vanish by the Klein
grading.

For an even word, append a nonzero triple \(X,Y,Z\) at fixed
distinct offsets near \(R\), with \(R\to+\infty\). In the
reference, dilate by \(1/R\), expand the two groups about \(0,1\),
and apply vacuum projection. Covariance cancels the input
dimension factors, leaving \(R^{-\Delta_1-\Delta_2}\) for
group outputs of dimensions \(\Delta_1,\Delta_2\).
Absolute convergence at one sufficiently large \(R_0\)
dominates all \(R\ge R_0\). Only the two vacuum outputs
survive, since both spectra are nonnegative with a unique
dimension-zero field. The limit is the product of the even
moment and the three-spin moment at the fixed offsets.
Section~\ref{mixed:odd} supplies the same clustering identity
for the plane spins. Divide by the common nonzero three-spin
moment to compare the even words. The empty word is normalized
to \(1\). This proves equality with \(\mathcal F\) of every
separated spin moment in one coherent sign convention.

\section{Cyclicity and the graded disk space}
\label{orb:cyclic}

For a separated spin word \(W\) inside the unit disk let \(f(W)\)
be its reference vacuum ket in the product of the graded spaces,
and let \(P_e\) project to total weight \(e\).
Use the empty word for the vacuum. Write
\begin{equation}
 B_e=\operatorname{span}\{P_e f(W):W\text{ in the disk}\},
 \qquad B=\bigoplus_e B_e .
 \label{orb:cyclicspan}
\end{equation}
Every weight space is finite-dimensional, and there are only
finitely many total weights below any fixed bound. Rotation of
the word multiplies its joint component of weights \((p,q)\)
by \(e^{i(p-q)\theta}\). Fourier projection inside the finite
grade puts each joint component in \(B\). In particular
a singleton supplies each spin state.

The subspace \(B\) is closed under every projected product.
Indeed, place two word shapes \(U,W\) at \(z+t u_i\) and
\(s w_j\), where \(0<|z|<1\) is fixed. Multiply by
\(t^{\sum_i\Delta_i}s^{\sum_j\Delta_j'}\), the input
normalizations for the two words. For small positive \(s,t\),
projection to a grade \(e\) after sewing gives
\begin{equation}
 \sum_{b,c}t^b s^c
 P_e\mathbb Y(P_b f(U);z,\bar z)P_c f(W).
 \label{orb:cyclicclosure}
\end{equation}
The absolute sum converges in the finite-dimensional grade:
test against a basis of its dual and use joint absolute sewing.
The result lies in \(B_e\), so the series is zero in the
quotient by \(B_e\). Successively subtracting lower powers,
dividing and taking limits in each variable gives zero for
each coefficient in the quotient. The strict gap in radii
to a fixed sewing configuration dominates the tails, and
only finitely many lower powers occur. The same reasoning
allows empty clusters, treating them as a vacuum at the center.
This proves closure under total projections, and Fourier
separation gives closure under the joint projections.

If \(B\) contains generators for the two vacuum chiral copies,
this closure makes \(B\) a submodule for the two mode algebras.
The external tensor products \(M_b\otimes M_b'\) are irreducible
for these algebras. To see this, consider a tuple of independent
vectors in one simple module \(M\). Its simultaneous orbit
under the mode algebra spans \(M^k\), where \(k\) is the tuple
length. A proper submodule of \(M^k\) would be annihilated by
a nonzero module map \(M^k\to M\), since \(M^k\) is a finite
direct sum of simples. Each component of the map is a scalar
endomorphism, giving a forbidden linear relation on the tuple.
The endomorphism assertion follows by choosing an eigenvector
on a nonzero finite-dimensional weight space and using
simplicity. Thus modes can prescribe independent images
on a finite independent tuple. Applied to one factor of a
nonzero tensor of finite rank, this isolates a pure tensor,
which generates both factors under their respective modes.
The full summands are pairwise inequivalent by their left
types. Hence any such \(B\) is a sum of whole summands.

Moreover, when \(B\) contains two whole summands, it contains
every fusion output between them. The canonical output tensor
in \cite[formula preceding Theorem~3.8]{HK} is nonzero for any
nonzero fusion dimension. Homogeneous inputs, finite-grade
tests and coefficients separate intertwiners on each side,
so the corresponding evaluations span the dual of the finite
intertwiner space. Independently choosing the two chiral
evaluations detects this nonzero tensor. Joint homogeneity
fixes the powers of the insertion coordinate, so using
conjugate coordinates preserves the detection. The projected
nonzero component belongs to \(B\), which then contains its
whole simple summand.

\subsection{Recovery of the chiral generators}

Let \(u\) be one of \(X,Y,Z\), and let \(w\) be a chiral vacuum
primary of even weight \(m\), or the Möbius-primary stress
vector at \(m=2\). Write \(\lambda_u(w)\) for the eigenvalue
of \(w_{m-1}\) on the left top. Use the notation
\(b(A,C)=P_0\mathbb Y(A;1,1)C\), identified with a scalar,
for the stripped vacuum coefficient on homogeneous states.
With \(1\) also denoting the vacuum vector, the three-point
identity gives
\begin{equation}
 b\bigl(w\otimes 1,P_{m,0}\mathbb Y(u;1,1)u\bigr)
    =\lambda_u(w)b(u,u).
 \label{orb:zeromode}
\end{equation}
Here \(P_{m,0}\) projects to joint weights \((m,0)\).
Indeed, with \(w\) at \(x\) and the spins at \(1,0\),
global covariance gives the dependence
\([x(x-1)]^{-m}\) times a scalar. The coefficient of
\(x^{-m}\) at \(0\) reads \(w_{m-1}u\), since higher
modes kill the top. The coefficient of \(x^{-2m}\) at
infinity selects precisely the indicated joint weight of
the spin pair. The two signs agree because \(m\) is even.
The values at separation \(1\) in \eqref{orb:zeromode}
denote the coefficient after stripping its single monomial
at smaller radii. The same argument works for the right
chiral algebra. The unit two-point normalization gives
\(b(u,u)=1\).

Right weight zero forces the right vacuum and the vacuum
summand, since all other lowest weights are positive.
The left weight-two space there consists of the stress
line, whose zero mode acts with eigenvalue \(h=1/16\)
on each spin. Equation \eqref{orb:zeromode} puts the stress
in \(B\), and then all its vacuum descendants by closure.
The left weight-four space has four dimensions. Three
come from the even oscillator partitions
\(1^4,2^2,3+1\), and one from the even charge state
\(w_{\mathrm{exp}}=e^{8a}+e^{-8a}\).
The descendants \(L_{-4}1,L_{-2}^2 1\) are independent,
as only the latter contains a quartic oscillator term.
The two primary directions are \(w_{\mathrm{exp}}\) and the
quartic oscillator primary \(w_{\mathrm{osc}}\) of
\cite[(3.1)]{DN}. Their vacuum coefficient functionals
annihilate the two descendants. For instance, commute their
weight-four coefficient modes through the Virasoro modes.
A remaining negative Virasoro mode is killed by vacuum
projection, and the final term on the vacuum has a mode
of nonnegative index, hence is zero.

In the conventions of \cite[Table~1]{AbeF}, the two zero-mode
values on the three spin tops form the matrix
\begin{equation}
 \frac1{128}
 \begin{pmatrix}
  -6&0\\
   3&1\\
   3&-1
 \end{pmatrix}
 \quad\text{in columns }(w_{\mathrm{osc}},w_{\mathrm{exp}}).
 \label{orb:rank}
\end{equation}
This has rank two. Equations \eqref{orb:zeromode} and
\eqref{orb:rank} give two independent pair vectors modulo the
descendants, so all left weight four is in \(B\). Repeating
the argument on the right gives both weight-four spaces.
Theorem~2.9 of \cite{DG} gives chiral generation by the stress
and the two weight-four states. Thus \(B\) contains both
chiral copies and is a sum of full simple summands as above.

The sufficient fusion edges are \(U_1U_1\supset J,E\),
\(U_1 E\supset U_3\), \(U_1U_3\supset P_+,P_-\), and
\(JT_i^+\supset T_i^-\) for \(i=1,2\), using
\cite[Theorem~3.4(ii),(v) and (1.1)]{AbeF}. The three spin
summands and the vacuum are already present. The nonzero
canonical tensors on these edges therefore give
\begin{equation}
 B_e=\mathcal F_e\quad\text{for every total weight }e .
 \label{orb:cyclicresult}
\end{equation}

\subsection{Separation by exterior spin words}

An exterior spin test \(\ell_U(v)\) is the vacuum projection
with the separated exterior spin insertions \(U\) and the
state \(v\) at zero. The exterior insertion points have modulus
greater than one. Let \(N_e\subset\mathcal F_e\) be the common
kernel of all these tests and \(N=\bigoplus_e N_e\).
At fixed \(e\), dilation shows that a vector in \(N_e\)
vanishes against spin tests at any set of distinct nonzero
positions. Place a further spin cluster of scale \(t\) about
a nonzero point \(z\) disjoint from the remaining tests and
zero. The resulting amplitude vanishes for all sufficiently
small positive \(t\). Extracting its cluster coefficients by
absolute sewing and \eqref{orb:cyclicresult} shows that a
single homogeneous \(A\in\mathcal F\) at \(z\) also gives
zero against \(v\in N_e\) with any remaining spin tests.

Now place \(z=r e^{i\theta}\) inside the exterior set,
multiply by \(r^{\Delta_A+e}\), and sew at zero.
Uniqueness of this absolutely convergent series in \(r\)
shows that each
\[
 P_f\mathbb Y(A;e^{i\theta},e^{-i\theta})v
\]
belongs to \(N_f\). For a homogeneous chiral \(A\), a fixed
total shift selects one mode, so \(N\) is invariant under all
chiral modes on both sides. It is therefore a sum of whole
simple summands by the same multiplicity-one argument.
If it contained one of them, its nonzero vacuum product
with the dual sector would give a nonzero vector of \(N_0\).
The empty exterior test detects the vacuum. Hence \(N=0\),
and the exterior spin tests separate each grade.

\subsection{Reflection and the Hilbert sum}

Use the plane reflected disk kernel for the real spin labels,
with antilinearity in the test word. Its positivity is the
reflection-positivity input for all finite combinations of
plane disk words in Sections~\ref{mixed:elliptic} and
\ref{mixed:basis}. On nonzero disk coordinates reflection
sends each \(u_i\) to \(1/\bar u_i\) with primary factor
\(|u_i|^{-2\Delta_i}\). By the moment comparison these are
precisely the weighted reference exterior tests. If \(W_t\)
denotes a word with positions multiplied by \(t\) and
prefactor \(t^{\sum_i\Delta_i}\), then for \(0<s,t\le1\)
the two-scale identity is
\begin{equation}
 K(U_s,W_t)=\sum_e (st)^e K_e(U,W),\qquad
 K_e(U,W)=\ell_U(P_e f(W)),
 \label{orb:twoscale}
\end{equation}
where \(\ell_U\) now includes the primary reflection factors.
To obtain the \(s^e\), dilate the entire reflected
configuration by \(s\). The reflection and rescaling prefactors
of \(U_s\) before dilation contribute \(s^{-\sum\Delta_i}\)
relative to \(U\). This cancels its factors from dilation,
and the inside word becomes \(W_{st}\).
Sewing at zero converges absolutely, including at \(s=t=1\),
by the strict separation of the two radii.

For a grade \(e\), choose \(0<a_j\le1\) and \(c_j\) with
\(\sum_j c_j a_j^f=0\) for every grade \(f<e\) and
\(\sum_j c_j a_j^e=1\). There are finitely many conditions.
Taking \(a_j=\rho^j\), \(0<\rho<1\), gives a Vandermonde
matrix on the distinct nodes \(\rho^f\).
Apply positivity to a finite combination of words
with each word replaced by \(\sum_j c_j W_{t a_j}\),
divide by \(t^{2e}\), and let \(t\downarrow0\).
Absolute convergence of \eqref{orb:twoscale} bounds the
tail with \(f>e\). This shows that \(K_e\) is a positive
semidefinite Hermitian kernel. It factors through \(P_e f\)
in the ket by \eqref{orb:twoscale} and in the bra by
Hermiticity. The span \eqref{orb:cyclicresult} and separation
by exterior words make the induced inner product
positive definite on \(\mathcal F_e\).

The map \(W\mapsto(P_e f(W))_e\) is isometric into the Hilbert
sum of these grades by \eqref{orb:twoscale}. Its closure
contains every grade by the same interpolation. For a fixed
word, in \(t^{-e}\sum_j c_j W_{t a_j}\) the lower grades
vanish and the \(e\)-component is fixed. The squared error
in the higher grades is bounded by
\[
 \Big(\sum_j |c_j|\Big)^2 \sum_{f>e}t^{2(f-e)}K_f(W,W),
\]
which tends to zero by summability at \(t=1\). Finite
linear combinations and \eqref{orb:cyclicresult} give the
entire Hilbert sum. Nonzero disk coordinates suffice for
the grade spans by continuity and finite dimension.
To extend the norm statement to a coordinate at zero,
choose \(g(x)=x/(1+cx)\) with \(c\ne0\) and no pole at
any of the other limiting points. The reflected metric
factor becomes
\[
 |u|^{-2\Delta}|g'(1/\bar u)|^\Delta
     =|\bar u+c|^{-2\Delta}.
\]
This is regular at zero and the transformed limiting
points are finite and distinct. Scalar covariance and
separated analyticity give continuity of the mixed kernel,
hence continuity in disk norm. The resulting completion
is the Hilbert direct sum by total grades with their
induced metrics.

\subsection{Joint state multiplicities}

Use an unshifted character variable \(x\), and set
\[
 P(x)=\prod_{n\ge1}(1-x^n)^{-1},\quad
 D(x)=\prod_{n\ge1}(1+x^n)^{-1},\quad
 \Theta_r(x)=\sum_{n\in\mathbb Z}x^{(8n+r)^2/16}.
\]
The characters of the eleven modules are
\begin{align}
 C_1&=(P\Theta_0+D)/2,& C_J&=(P\Theta_0-D)/2,
 \nonumber\\
 C_{U_r}&=P\Theta_r \quad (1\le r\le3),&
 C_{P_\pm}&=P\Theta_4/2,
 \nonumber\\
 C_{T_i^\pm}(x)
   &=\frac{x^{1/16}}2
     \left(\prod_{n\ge1}(1-x^{n-1/2})^{-1}
          \ \pm\prod_{n\ge1}(1+x^{n-1/2})^{-1}\right),
   && i=1,2 .
 \label{orb:characters}
\end{align}
Here \(C_{U_2}=C_E\). The untwisted oscillator factor is \(P\).
In the inversion trace only charge zero contributes, with a
minus sign for each oscillator creation, giving \(D\).
In the half-lattice residue all charges are paired by
inversion, so the two characters are equal halves. The
twisted oscillator construction \cite[Section~2.2]{DN} has
half-integer creations above weight \(1/16\), and its two
inversion parities give the two half-sums. Thus the
joint dimension is
\begin{equation}
 \dim\mathcal F_{p,q}=[x^p y^q]\sum_b C_b(x)C_b(y).
 \label{orb:multiplicities}
\end{equation}
For example it is three at each of
\((1,1)\) and \((9/16,9/16)\). The eleven summands in
\eqref{orb:reference} are the decomposition for the two
extended chiral algebras. Formula \eqref{orb:multiplicities}
includes all descendants and their relations.

\section{Recovery of the sphere products}
\label{orb:products}

We now recover the products on the algebraic sum of the grades
in \eqref{orb:reference}. The data used in the recovery are
the separated continuum spin moments, with the mesh limit
taken before any of the following coefficient limits.

Choose distinct centers \(c_j\) and word shapes \(W_j=(x_{ji})_i\)
in translated disk coordinates, allowing any fixed spin labels.
Insert their spin words at \(c_j+t_j x_{ji}\) with \(t_j>0\),
and multiply by \(\prod_j t_j^{D_j}\), where \(D_j\) is the sum
of input dimensions in the \(j\)-th word. Include any additional
separated spin spectators. The moment comparison and full-field
sewing identify the normalized moment with
\begin{equation}
 \sum_{e_1,\ldots,e_k}\prod_j t_j^{e_j}
 \left\langle
      \prod_{j=1}^k(P_{e_j}f(W_j))(c_j)
      \ \text{spin spectators}
 \right\rangle_{\mathcal F}.
 \label{orb:groupcoeffs}
\end{equation}
To apply the sewing axiom, give every spectator a singleton
group and project the entire product to the vacuum. For upper
scales \(T_j>0\) choose the radii \(T_j\max_i|x_{ji}|\) so that
each pair satisfies the strict disjoint-disk inequality,
including the spectator groups. Joint-weight sewing gives
absolute summability at these scales and therefore after
regrouping by total weights. In a single scale, subtract the
finitely many lower powers, divide by the required power, and
take its limit. The remaining terms tend to zero by domination
at \(T_j\). Repeating for every coordinate yields the
coefficients in \eqref{orb:groupcoeffs} in any order.
Rotation of a shape separates the different angular momenta
at a given total weight. Additional extracted fields at other
centers can be supplied by including more spin clusters in
the same identity.

For each grade \(e\), choose finitely many projected words
\(A_i=P_e f(W_i)\) that form a basis, and choose exterior
spin tests \(\ell_j\) for which the square matrix
\(M_{ji}=\ell_j(A_i)\) is invertible. The existence of these
choices follows from \eqref{orb:cyclicresult} and the
separation proof in Section~\ref{orb:cyclic}.
Their evaluations are observable coefficients of
\eqref{orb:groupcoeffs}. Relations between projected words
give zero against all other clusters by multilinearity of that
identity. Conversely separation detects any nonzero
difference by an exterior test.

For homogeneous inputs \(v_1,v_2\) of total weights \(d_1,d_2\),
use their linear combinations of projected words at centers
\(rz,0\), with \(z\ne0\) fixed. Keep \(r>0\) fixed while
extracting both input coefficients in \eqref{orb:groupcoeffs}.
The corresponding input radii may depend on \(r\).
Then multiply by \(r^{d_1+d_2}\) and extract the output
power \(r^e\) as \(r\downarrow0\) against the fixed exterior
tests. Covariance and sewing at zero give precisely
\begin{equation}
 c_j=\ell_j\!\left(P_e\mathbb Y(v_1;z,\bar z)v_2\right).
 \label{orb:producttests}
\end{equation}
If the output is \(\sum_i a_i A_i\), its coordinates are
\(a_i=\sum_j(M^{-1})_{ij}c_j\). This recovers the vector
in the entire grade, including coincident weights in
different sectors or descendant spaces. Split the two inputs
into joint weight components in their finite grades. Joint projections
and the known input weights fix each monomial in \(z,\bar z\),
so the same algorithm recovers the individual mode
coefficients and every finite-energy matrix element.
Equation \eqref{orb:groupcoeffs} also recovers arbitrary
finite-state sphere amplitudes on disjoint charts, with their
continuations given by the separated reference amplitudes.

Consequently the spin-generated four-state sphere theory has
both copies of the extended chiral algebra \(V_{\sqrt8\mathbb Z}^+\),
the diagonal summands of \eqref{orb:reference}, the multiplicities
\eqref{orb:multiplicities}, and the canonical full products
in the recovered bases. The three normalized spin insertions
give its entire spin moment hierarchy. The reflection
construction identifies the corresponding disk completion
with the graded Hilbert sum of Section~\ref{orb:cyclic}.
All product statements concern the algebraic sum and
finite-energy tests.

%% file: paper.bbl
\begin{thebibliography}{99}
\bibitem{AbeF} T. Abe. \emph{Fusion Rules for the Charge Conjugation Orbifold}. \arxiv{math/0006101v1}.

\bibitem{AbeR} T. Abe. \emph{Rationality of the vertex operator algebra \(V_L^+\) for a positive definite even lattice \(L\)}. \arxiv{math/0311210v1}.

\bibitem{ADHLM} E. Averous, H. Duminil-Copin, T. He, P. Lammers, I. Manolescu. \emph{Conformal invariance of the planar four-state Potts model and its random-cluster representation}. \arxiv{2610.08507v1}.

\bibitem{CX} H.-B. Chen, J. Xia. \emph{Multi-point functions of a full-plane two-state fuzzy 4-Potts model}. \arxiv{2605.31374v2}.

\bibitem{DN} C. Dong, K. Nagatomo. \emph{Representations of vertex operator algebra \(V_L^+\) for rank one lattice \(L\)}. \arxiv{math/9807168v1}.

\bibitem{DG} C. Dong, R. L. Griess Jr. \emph{Rank one lattice type vertex operator algebras and their automorphism groups}. \arxiv{q-alg/9710017v2}.

\bibitem{DM} H. Duminil-Copin, I. Manolescu. \emph{Planar random-cluster model: scaling relations}. \arxiv{2011.15090v1}.

\bibitem{HM} U. T. Hansen, I. Manolescu. \emph{Universality of Large-Scale Geometry For Critical Random-Cluster Models}. \arxiv{2611.00425v1}.

\bibitem{HK} Y.-Z. Huang, L. Kong. \emph{Full field algebras}. \arxiv{math/0511328v2}.

\bibitem{HuangR} Y.-Z. Huang. \emph{Rigidity and modularity of vertex tensor categories}. \arxiv{math/0502533v2}.

\bibitem{KW} A. Kemppainen, W. Werner. \emph{The nested simple conformal loop ensembles in the Riemann sphere}. \arxiv{1402.2433v2}.

\bibitem{Pn} Y. R. Pei. \emph{Multi-point spin correlations of the critical four-state random-cluster model on bi-periodic isoradial graphs}. Zenodo, 2026. \DOI{10.5281/zenodo.25023113}.

\bibitem{P2} Y. R. Pei. \emph{Orbit-normalized two-point connectivity of the critical four-state random-cluster model on bi-periodic isoradial graphs}. Zenodo, 2026. \DOI{10.5281/zenodo.25022810}.

\bibitem{Tail} Y. R. Pei. \emph{Four alternating FK arms from convergence of a single chordal interface}. Zenodo, 2026. \DOI{10.5281/zenodo.25266655}.

\bibitem{PRS} M. Picco, S. Ribault, R. Santachiara. \emph{On four-point connectivities in the critical 2d Potts model}. \arxiv{1906.02566v2}.

\end{thebibliography}
